\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{prlblue}{HTML}{1F5AA6}
\definecolor{prlbluefill}{HTML}{DCEAF7}
\definecolor{prlpurple}{HTML}{5B3A82}
\definecolor{prlpurplefill}{HTML}{EEE7F5}
\definecolor{prlverm}{HTML}{D55E00}
\definecolor{prlslate}{HTML}{4A525D}

\newcommand{\papertitle}{Lieb--Schultz--Mattis Constraints Beyond Ground States\\[0.14em]
  and Low-Temperature Thermodynamics of Two-Dimensional Bose Metals}
\newcommand{\pdfpapertitle}{Lieb-Schultz-Mattis Constraints Beyond Ground States and Low-Temperature Thermodynamics of Two-Dimensional Bose Metals}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 27, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Lieb-Schultz-Mattis constraints beyond ground states, superpolynomial open energy shells, single-sector extensive state counts, and low-temperature thermodynamics of two-dimensional Bose metals},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.35\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.20\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{holsmthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{holsmrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{holsmthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{holsmrem}

\newtheorem{definition}[theorem]{Definition}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.38\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{7.0mm}%
    \setlength{\rightmargin}{7.0mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.04}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.30\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\Id}{\mathbf 1}
\newcommand{\ind}[1]{\mathbf 1_{#1}}
\newcommand{\half}{\tfrac{1}{2}}
\newcommand{\RePart}{\operatorname{Re}}
\newcommand{\ImPart}{\operatorname{Im}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\ad}{\operatorname{ad}}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1, #2\rangle}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\Ghat}{\widehat{G}}
\newcommand{\calH}{\mathcal H}
\newcommand{\calM}{\mathcal M}
\newcommand{\calE}{\mathcal E}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{12.2pt}{16.2pt}\selectfont\papertitle\par}
  \vspace{0.46\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
Most higher-dimensional Lieb--Schultz--Mattis (LSM) theorems restrict to fixed-rank ground-state manifolds or assume a persistent gap under adiabatic flux threading, while putative two-dimensional Bose metals lack nonperturbative bounds linking zero-temperature optical response to finite-volume spectra and low-temperature thermodynamics. We resolve both questions for two-dimensional translation-invariant, finite-range lattice models with finite-dimensional unit cells, commuting integer on-site charges, and locally charge-conserving interactions on compatible finite tori, including tilted geometries. First, without any optical hypothesis, rank bound, bandwidth restriction below the cut, or flux-gap assumption, we prove a rank-free LSM orbit law in every fixed integer charge sector \(Q = N\): across any empty open gap \((b, b + g)\) of width \(g = C(\log L)/L\) on a sufficiently large bounded-shape torus of volume \(V = L^2\), the momentum-resolved level counts at or below \(b\) obey \(m_b(k) = m_b(k + N p)\) and the total count \(d_b\) is divisible by the orbit size \(D_N\), determined directly by the exact integer charge \(N\) and the torus geometry rather than a limiting filling fraction. Consequently, any band separated by empty margins of width \(g\) at both ends (including excited or extensively degenerate manifolds) distributes uniformly across all \(V\) momentum sectors whenever \(\gcd(N, V) = 1\), while any cut with \(D_N \nmid d_b\) contains an eigenvalue within \(g\), forcing levels from any nonempty cut to accumulate up to multiplicity \(D_N\) at spacing \(g\). Second, characterizing a two-dimensional Bose metal by two-sided linear imaginary-frequency optical response \(F_\nu(v) \asymp \nu\) along both axes, we prove unconditionally that the large-radius uniform Peierls response \(F_\nu(v)\) at imaginary frequency \(\nu > 0\) exists in every translation-invariant plane state; whenever normalized reference states of definite charge and momentum, with vanishing spectral support width above the sector bottom, on tori with diverging shortest period converge locally to a state obeying \(F_\nu(v) \asymp \nu\), every fixed open energy shell \(((1-\delta)E, (1+\delta)E)\) carries superpolynomial multiplicity \(\ge V^d\) simultaneously at every momentum inside a cone of radius proportional to \(E\) centered at the reference momentum. Third, without requiring convergence or phase selection of finite-volume periodic ground states, if even a single translation-invariant energy-density minimizer on the plane obeys \(F_\nu(v) \asymp \nu\), then for every bounded-shape torus and every \(u \in (0, u_0]\) with \(L u \ge B\) there exists an integer charge sector (depending on the torus and \(u\)) whose logarithmic state count in the excitation-energy window \([a u V, u V]\) above the finite-volume ground energy \(E_0\) is at least \(c V u^{3/4}\), even if periodic boundary conditions favor a competing ordered or insulating phase. Combined with an unconditional, convex, shape-independent grand-canonical pressure \(P(T)\) for which the minimum invariant energy density is attained and equals \(-P(0)\), this extensive state count forces the low-temperature pressure increment \(P(T) - P(0) \ge c' T^4\), thermal and Gibbs entropy lower bounds \(P'_+(T) \ge P'_-(T) \ge c' T^3\) and \(\liminf s(T) \ge c' T^3\), and microcanonical entropy \(\liminf \sigma(u) \ge c u^{3/4}\), ruling out thermally activated entropy density purely from zero-temperature imaginary-frequency optical response. All sixteen underlying theorems are formally verified in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

Nonperturbative spectral constraints govern the low-energy landscape of interacting quantum lattice systems wherever perturbative quasiparticle descriptions fail. Two complementary questions motivate this paper. The first concerns the higher-dimensional Lieb--Schultz--Mattis (LSM) theorem~\cite{Lieb1961,Oshikawa2000,Hastings2004,Nachtergaele2007}: for a translation-invariant, finite-range \(U(1)\)-symmetric lattice Hamiltonian on a two-dimensional torus in an exact integer charge sector \(Q = N\), what forces momentum-resolved spectral multiplicities below a cut \(b\) to be invariant under momentum shifts \(k \mapsto k + N p\)? Adiabatic flux-threading arguments~\cite{Oshikawa2000,Yao2020} assume that the spectral gap persists throughout flux insertion, while rigorous zero-flux results establish gap upper bounds above a unique ground state~\cite{Hastings2004,Nachtergaele2007} or fractional indices for a size-independent ground-state rank \(p\) with bandwidth strictly smaller than half the gap~\cite{Bachmann2021}. Related approaches connect the Drude weight to low-lying energies at flux-shifted momenta~\cite{Oshikawa2003} or construct low-energy states under additional assumptions on local gaps and matrix elements~\cite{Hastings2005}. None of these frameworks determines the full momentum-resolved multiplicities below an arbitrary gapped spectral cut when both the rank and the energy spread below the cut grow with volume, as in excited isolated bands or highly degenerate low-energy manifolds.

The second question is motivated by finite critical resistance at the superconductor--insulator transition in two dimensions~\cite{Fisher1990}, proposals for zero-temperature \emph{Bose-metal} phases~\cite{Das1999,Phillips2003}, and the broader phenomenology of anomalous metals~\cite{Kapitulnik2019}. We focus on dissipative optical response with vanishing Drude weight, keeping the distinction between charge stiffness and superfluid stiffness explicit~\cite{Kohn1964,Scalapino1993}. In equilibrium boson models, the imaginary-frequency conductivity is naturally expressed through a frequency-dependent stiffness divided by the Matsubara frequency~\cite{Wallin1994}. On the imaginary (Matsubara) frequency axis \(\nu > 0\), two-sided linear infrared scaling \(F_\nu(v) \asymp \nu\) of the contact-inclusive uniform Peierls response \(F_\nu(v)\) along the two coordinate axes encodes a vanishing zero-frequency imaginary-axis weight together with a linear low-frequency response, without requiring analytic continuation to real frequencies. What finite-volume excitation multiplicities and low-temperature thermodynamic signatures are forced by this imaginary-frequency optical behavior alone, without assuming Fermi surfaces, quasiparticles, weak coupling, spatial inversion symmetry, or even convergence of finite-volume periodic ground states to a metallic phase?

We resolve both questions within a unified framework for arbitrary finite-range two-dimensional \(U(1)\) lattice models on arbitrary finite quotients of \(\Z^2\). Figure~\ref{fig:overview} illustrates the three distinct spectral regimes established in this paper alongside the underlying strip-separation and torus-embedding geometry.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.10,0.90) rectangle (7.95,5.55);
  \fill[white] (1.10,0.90) rectangle (7.95,5.55);


  \fill[prlbluefill]
    (2.47,3.17) -- (7.15,5.55) -- (7.95,5.55) -- (7.95,4.56) -- cycle;
  \draw[prlblue,line width=1.15pt] (2.47,3.17) -- (7.95,4.56);
  \draw[prlblue,line width=0.95pt,densely dashed] (2.47,3.17) -- (7.15,5.55);
  \fill[prlblue] (2.47,3.17) circle (1.7pt);

  \fill[prlpurplefill] (2.70,2.21088) rectangle (7.95,2.42476);
  \draw[prlpurple,line width=0.8pt,densely dotted] (2.70,2.21088) -- (7.95,2.21088);
  \draw[prlpurple,line width=0.8pt,densely dotted] (2.70,2.42476) -- (7.95,2.42476);
  \draw[prlpurple,line width=0.65pt,->] (2.70,2.33983) -- (7.75,2.33983);

  \draw[prlverm,line width=1.15pt,dash dot]
    (1.10,1.80) -- (2.24,1.60) -- (3.38,1.39) -- (4.53,1.16) -- (5.67,0.91);

  \node[anchor=east,font=\fontsize{6.1pt}{6.9pt}\selectfont,text=prlblue]
    at (7.86,5.10) {\(L u \ge B\)};
  \node[anchor=east,font=\fontsize{6.1pt}{6.9pt}\selectfont,text=prlblue]
    at (7.86,4.72) {\(\log d_q \ge c V u^{3/4}\)};
  \node[anchor=west,font=\scriptsize,text=prlpurple]
    at (2.82,2.66) {\(d_{N,k} \ge V^d\) in \(((1-\delta)E,(1+\delta)E)\)};
  \node[anchor=west,font=\scriptsize,text=prlverm]
    at (1.35,1.98) {\(g(L) = C(\log L)/L\)};

  \draw[prlblue,line width=1.1pt] (5.26,1.68) -- (5.70,1.68);
  \node[anchor=west,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=prlblue,inner sep=0pt]
    at (5.78,1.68) {\(E_{\max} = B L\)};
  \draw[prlblue,densely dashed,line width=0.95pt] (5.26,1.38) -- (5.70,1.38);
  \node[anchor=west,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=prlblue,inner sep=0pt]
    at (5.78,1.38) {\(E_{\max} = u_0 L^2\)};
  \draw[prlverm,dash dot,line width=1.1pt] (5.26,1.08) -- (5.70,1.08);
  \node[anchor=west,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=prlverm,inner sep=0pt]
    at (5.78,1.08) {LSM cut gap};
\end{scope}

\draw[black,line width=0.7pt] (1.10,0.90) rectangle (7.95,5.55);
\foreach \tx/\tl in {1.10/1, 3.38/2, 5.67/3, 7.95/4} {
  \draw[black,line width=0.55pt] (\tx,0.90) -- (\tx,1.03);
  \draw[black,line width=0.55pt] (\tx,5.55) -- (\tx,5.42);
  \node[below=2pt,font=\scriptsize] at (\tx,0.90) {\(10^{\tl}\)};
}
\foreach \tx in {2.24,4.53,6.81} {
  \draw[black,line width=0.4pt] (\tx,0.90) -- (\tx,0.98);
  \draw[black,line width=0.4pt] (\tx,5.55) -- (\tx,5.47);
}
\foreach \ty/\tl in {0.90/-2, 2.06/0, 3.22/2, 4.39/4, 5.55/6} {
  \draw[black,line width=0.55pt] (1.10,\ty) -- (1.23,\ty);
  \draw[black,line width=0.55pt] (7.95,\ty) -- (7.82,\ty);
  \node[left=2pt,font=\scriptsize] at (1.10,\ty) {\(10^{\tl}\)};
}
\foreach \ty in {1.48,2.64,3.81,4.97} {
  \draw[black,line width=0.4pt] (1.10,\ty) -- (1.18,\ty);
  \draw[black,line width=0.4pt] (7.95,\ty) -- (7.87,\ty);
}
\node[anchor=north west,font=\footnotesize\bfseries,inner sep=3.5pt] at (1.16,5.51) {(a)};
\node[font=\footnotesize] at (4.52,0.28) {Linear torus scale \(L = \sqrt{V}\)};
\node[rotate=90,font=\footnotesize] at (0.28,3.22) {Energy scale \(E\)};

\node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (8.55,5.51) {(b)};

\begin{scope}[shift={(8.85,3.38)}]
  \draw[prlslate,line width=0.8pt] (0.20,0.20) -- (3.00,0.55) -- (3.40,1.80) -- (0.60,1.45) -- cycle;
  \fill[prlbluefill] (0.92,0.29) -- (1.42,0.35) -- (1.82,1.60) -- (1.32,1.54) -- cycle;
  \fill[prlpurplefill] (2.06,0.43) -- (2.56,0.49) -- (2.96,1.74) -- (2.46,1.68) -- cycle;
  \draw[prlblue,line width=0.9pt] (1.17,0.32) -- (1.57,1.57);
  \draw[prlpurple,line width=0.9pt,densely dashed] (2.31,0.46) -- (2.71,1.71);
  \node[font=\scriptsize,text=prlblue] at (1.16,1.78) {\(U_0(t)\)};
  \node[font=\scriptsize,text=prlpurple] at (2.72,1.93) {\(Z(t)\)};
  \node[anchor=west,font=\fontsize{6.2pt}{7.2pt}\selectfont,text=prlslate,align=left] at (4.06,1.12)
    {\([U_0(t),Z(t)]=0\)\\[-0.5pt]
     \(\norm{[P,U_0(2\pi)Z(2\pi)]}\le\varepsilon\)\\[-0.5pt]
     \(k \mapsto k + Np\)};
  \draw[prlverm,line width=0.8pt,->] (3.48,1.12) -- (3.96,1.12);
  \node[font=\fontsize{6.3pt}{7.2pt}\selectfont,text=prlslate] at (1.80,-0.02)
    {Tilted quotient \(q : \Z^2 \twoheadrightarrow G\)};
\end{scope}

\draw[prlslate!30,line width=0.45pt] (8.75,3.06) -- (15.55,3.06);

\begin{scope}[shift={(8.85,0.62)}]
  \draw[prlslate,densely dashed,line width=0.75pt] (0.20,0.30) rectangle (3.55,2.12);
  \fill[prlbluefill!55] (0.72,0.58) rectangle (3.03,1.84);
  \draw[prlblue,line width=1.05pt] (1.28,0.82) rectangle (2.48,1.60);
  \foreach \sx in {1.28,1.58,1.88,2.18,2.48} {
    \fill[prlverm] (\sx,0.82) circle (1.25pt);
    \fill[prlverm] (\sx,1.60) circle (1.25pt);
  }
  \node[font=\scriptsize,text=prlblue] at (1.88,1.21) {Target \(X\)};
  \node[anchor=west,font=\fontsize{6.3pt}{7.2pt}\selectfont,text=prlslate,align=left] at (4.06,1.24)
    {Minimizer \(\omega\)\\[-0.5pt]
     \(\phi(K)\le K_{\mathrm{aux}}+2JL\)\\[-0.5pt]
     \(O(L)\) seam cost};
  \draw[prlblue,line width=0.8pt,->] (3.62,1.24) -- (3.96,1.24);
  \node[font=\fontsize{6.3pt}{7.2pt}\selectfont,text=prlslate] at (1.88,0.06)
    {Auxiliary region \(L_{\mathrm{aux}} \gg L\)};
\end{scope}
\end{tikzpicture}
\caption{Spectral regimes and geometric constructions.
\textbf{(a)}~Schematic log-log \((L, E)\) map of the three counting regimes established for a finite-range two-dimensional \(U(1)\) lattice model on tori of volume \(V = L^2\) (illustrative parameters \(C = 1.5\), \(u_0 = 0.05\), \(B = 2.0\), \(E = 3\), \(\delta = 0.4\); not certified constants). Unproved exterior regions are left white. At any spectral cut \(b\), an empty open gap \((b, b + g(L))\) of width \(g(L) = C(\log L)/L\) (vermilion dash-dotted curve) enforces the exact momentum orbit law \(m_b(k) = m_b(k + N p)\) regardless of rank (Theorem~\ref{thm:main-orbit}). At fixed positive energy \(E > 0\) above \(\beta_i\) (plum band), local convergence to a state obeying~\eqref{eq:ir-linear} forces superpolynomial multiplicity \(\ge V^d\) at every relative momentum \(k - k_i\) inside a cone of radius \(c_* E\) (Theorem~\ref{thm:main-shells}). In the extensive wedge \(B L \le E_{\max} \le u_0 L^2\) (pale blue, where \(E_{\max} = u V\) and states are counted in \([a E_{\max}, E_{\max}]\)), a single energy-density minimizer obeying~\eqref{eq:ir-linear} enforces \(\log d_q \ge c V u^{3/4}\) in one charge sector without periodic ground-state convergence (Theorem~\ref{thm:main-extensive}).
\textbf{(b)}~Top: tilted torus with transverse strip separated into commuting edge unitaries \(U_0(t), Z(t)\) obeying \(\norm{[P, U_0(2\pi) Z(2\pi)]} \le \varepsilon\); combining \(U_0(2\pi)\) with the inverse linear charge ramp and projection onto \(P\) generates the momentum shift \(k \mapsto k + N p\). Bottom: embedding a fixed target torus \(X\) inside an expanding auxiliary region of a plane energy-density minimizer \(\omega\), separating bulk from exterior at boundary cost \(O(L)\).}
\label{fig:overview}
\end{figure}

\subsection{Microscopic lattice setup}\label{subsec:setup}

Throughout this paper, we set the unit-cell area, elementary charge unit, and \(\hbar\) to \(1\), take all logarithms to be natural, and equip \(\R^2\) with the maximum norm \(\norm{(x,y)}_\infty = \max(\abs{x},\abs{y})\) and standard pairing \(u \cdot v = u_1 v_1 + u_2 v_2\). Let \(e_1 = (1,0)\) and \(e_2 = (0,1)\) denote the coordinate unit vectors.

A finite periodic identification of \(\Z^2\) is specified by a surjective group homomorphism \(q : \Z^2 \twoheadrightarrow G\) onto a finite abelian group \(G\). We write
\begin{equation}\label{eq:torus-scales}
  V = \abs{G}, \qquad L = \sqrt{V}, \qquad
  \ell(q) = \min_{0 \ne z \in \ker q} \norm{z}_\infty
\end{equation}
for the volume, linear size, and shortest nonzero period of the quotient. A \emph{shape bound} \(D > 0\) means \(\ell(q) \ge L / D\). A sequence of tori \(\{X_i\}\) is \emph{growing of bounded shape \(D\)} if \(D > 0\), \(L_i \to \infty\), and \(\ell(q_i) \ge L_i / D\) for all sufficiently large \(i\); by contrast, a sequence has \emph{diverging shortest period} if \(\ell(q_i) \to \infty\) with no aspect-ratio restriction. Both conditions depend only on the period lattice \(\ker q\) and include arbitrary tilted tori.

Fix a finite nonempty on-site basis set \(\sigma\). For every finite index set \(I\), let \(\calH_I = \ell^2(\sigma^I)\) be the tensor-product Hilbert space of complex dimension \(\abs{\sigma}^{\abs{I}}\). Every injection \(f : I \hookrightarrow J\) induces a canonical unital \(*\)-algebra embedding \(\iota_f : \mathcal{B}(\calH_I) \to \mathcal{B}(\calH_J)\) acting as the identity on all spectator sites outside \(f(I)\).

\begin{definition}[Microscopic finite-range \(U(1)\) lattice model]\label{def:model}
A \emph{microscopic model} \(A = (S, h, \{n_a, \rho_a\}_{a \in \mathcal{I}})\) consists of a finite cluster \(S \subset \Z^2\) containing \(0\), a Hermitian interaction matrix \(h \in \mathcal{B}(\calH_S)\) (incorporating any fixed chemical potential), and a finite index set \(\mathcal{I}\) of commuting Hermitian single-cell charge operators \(n_a \in \mathcal{B}(\calH_{\{0\}})\) at intracell positions \(\rho_a \in \R^2\) such that
\begin{equation}\label{eq:model-axioms}
  \ee^{2\pi\ii n_a} = \Id \quad (\forall a \in \mathcal{I}),
  \qquad
  \bigl[n_a, n_b\bigr] = 0 \quad (\forall a, b \in \mathcal{I}),
  \qquad
  \biggl[h, \sum_{a \in \mathcal{I}} \sum_{s \in S} n_{s,a}\biggr] = 0,
\end{equation}
where \(n_{s,a} = \iota_{s}(n_a)\) acts on site \(s \in S\).
\end{definition}

A finite sum of termwise charge-conserving local interactions per unit cell fits Definition~\ref{def:model} by passing to the union of their supports. A quotient \(q : \Z^2 \twoheadrightarrow G\) defines a valid \emph{torus sample} \(X\) of \(A\) whenever \(q\) is injective on \(S\). Translating \(h\) and \(n_a\) via the injections \(s \mapsto x + q(s)\) yields the finite-volume Hamiltonian, total charge, ground energy, and shifted Hamiltonian on \(\calH_G = \ell^2(\sigma^G)\):
\begin{equation}\label{eq:torus-HQ}
  H = \sum_{x \in G} h_x, \qquad
  Q = \sum_{x \in G} \sum_{a \in \mathcal{I}} n_{x,a}, \qquad
  E_0 = \min \spec(H), \qquad
  K = H - E_0 \Id.
\end{equation}
Because \([H, Q] = 0\) and \(\ee^{2\pi\ii Q} = \Id\), \(H\) restricts to each exact integer charge eigenspace \(\calH_N = \ker(Q - N\Id)\) (\(N \in \Z\)), with compressed Hamiltonian \(H_N = H|_{\calH_N}\). Unitary lattice translations \(U_z\) on \(\calH_G\) act by \((U_z \psi)(\xi) = \psi(\xi(\cdot + z))\) so that \(U_z h_x U_z^\dagger = h_{x+z}\) and \(U_z n_{x,a} U_z^\dagger = n_{x+z,a}\). Writing \(\Ghat\) for the Pontryagin dual group of characters \(k : G \to \C^\times\) (with additive notation \((k + p)(x) = k(x) p(x)\)), the momentum-\(k\) eigenspace is \(\calH^{(k)} = \{\psi : U_z \psi = k(z)\psi\ \forall z \in G\}\). A vector \(u \in \R^2\) represents a character \(p \in \Ghat\) if \(p(q(z)) = \ee^{\ii u \cdot z}\) for all \(z \in \Z^2\). For any self-adjoint operator \(M\) and any Borel set \(I \subset \R\), we denote by \(\mathcal{L}_M(I) = \mathrm{span}\{\psi : \exists e \in I,\ M\psi = e\psi\}\) the basis-independent spectral subspace, and measure all spectral multiplicities as complex vector-space dimensions (including degeneracies).

On the infinite plane, a \emph{translation-invariant algebraic state} \(\omega\) assigns to every finite placement \(f : I \hookrightarrow \Z^2\) a normalized positive complex-linear functional \(\omega_f : \mathcal{B}(\calH_I) \to \C\) compatible with inclusions \(\omega_g(\iota_e(Y)) = \omega_{g \circ e}(Y)\) and translations \(\omega_{t + f}(Y) = \omega_f(Y)\) for all \(t \in \Z^2\). Such a state is an \emph{energy-density minimizer} for \(A\) if
\begin{equation}\label{eq:minimizer}
  \RePart \omega_{\mathrm{inc}_S}(h) \le \RePart \nu_{\mathrm{inc}_S}(h)
\end{equation}
for every translation-invariant algebraic state \(\nu\). Notice that~\eqref{eq:minimizer} requires no Hilbert-space realization, purity, clustering, ergodicity, or spectral gap.

To formulate the zero-temperature optical response cleanly on the infinite plane, define for each direction \(v \in \R^2\) the anti-Hermitian local Peierls polarization, Hermitian local current, and diamagnetic contact term on \(S\):
\begin{equation}\label{eq:local-peierls}
  Y_v = -\ii \sum_{s \in S} \sum_{a \in \mathcal{I}} \bigl(v \cdot (s + \rho_a)\bigr)\, n_{s,a},
  \qquad
  A_v = [h, Y_v],
  \qquad
  D_v = [Y_v^\dagger, A_v].
\end{equation}
For a spatial cutoff \(R \in \R\), set \(C_R = ([-R, R]^2 \cap \Z^2) \cup \{0\}\), let \(W_R = C_R + S\), and translate \(h\) and \(A_v\) onto \(\calH_{W_R}\) to form \(H_R = \sum_{x \in C_R} h_x\) and \(A_{R,v} = \sum_{x \in C_R} A_{x,v}\). With the retarded Matsubara kernel \(k(z) = z / (1 + z^2)\) acting on matrix elements in an eigenbasis of \(H_R\) via \((k(\ad_{H_R}/\nu) B)_{ij} = k((E_i - E_j)/\nu) B_{ij}\), define for \(\nu > 0\) the cutoff per-cell Peierls response
\begin{equation}\label{eq:F-nu-R}
  F_{\nu, R}(v) = \RePart \omega_{\mathrm{inc}_{W_R}}\!\Bigl(
    D_{0,v} - \nu^{-1} \bigl[A_{R,v}^\dagger,\; k(\ad_{H_R}/\nu) A_{0,v}\bigr]
  \Bigr),
  \qquad
  F_\nu(v) = \lim_{R \to \infty} F_{\nu, R}(v).
\end{equation}
We say that \(\omega\) satisfies the \emph{two-sided infrared linear optical condition} if
\begin{equation}\label{eq:ir-linear}
  0 < \liminf_{\nu \downarrow 0} \frac{F_\nu(v)}{\nu}
  \le \limsup_{\nu \downarrow 0} \frac{F_\nu(v)}{\nu} < \infty
  \qquad (v \in \{e_1, e_2\}).
\end{equation}
This condition allows arbitrary bounded oscillations of \(F_\nu(v)/\nu\) as \(\nu \downarrow 0\), requires no real-axis regularity, and immediately forces \(F_\nu(v) \to 0\) (vanishing zero-frequency imaginary-axis weight, without asserting equivalence to finite real-frequency DC conductivity).

\subsection{Main theorems}\label{subsec:main}

We now state our four principal theorems; stronger abstract-sector versions and proof sketches appear in Sections~\ref{sec:orbit}--\ref{sec:pressure}.

\begin{theorem}[Rank-free momentum orbit law and spectral spacing]\label{thm:main-orbit}
Fix a microscopic model \(A\) and a shape bound \(D > 0\).
\begin{enumerate}
  \item \emph{Momentum orbit law:} There exist \(C, L_0 > 0\) such that for every torus sample \(X\) of \(A\) with \(\ell(q) \ge L / D\) and \(L \ge L_0\), every integer total charge \(N \in \Z\), and every real cut \(b \in \R\), setting \(g = C (\log L) / L\), if \(H_N\) has no eigenvalue in the open interval \((b, b + g)\), then the cumulative dimension \(d_b = \dim \mathcal{L}_{H_N}((-\infty, b])\) and the momentum-resolved dimensions \(m_b(k) = \dim(\mathcal{L}_{H_N}((-\infty, b]) \cap \calH^{(k)})\) satisfy
  \begin{equation}\label{eq:main-orbit-eq}
    m_b(k) = m_b(k + N p) \quad (\forall k, p \in \Ghat),
    \qquad
    D_N := \abs{N \Ghat} \ \text{divides}\ d_b,
  \end{equation}
  and whenever \(\gcd(N, V) = 1\), \(m_b(k) = m_b(l)\) for all \(k, l \in \Ghat\). If \(a \le b\) also has no eigenvalue of \(H_N\) in \((a, a + g)\), then~\eqref{eq:main-orbit-eq} holds verbatim on the isolated band \((a, b]\).
  \item \emph{Smith normal form of the orbit size:} Every finite quotient \(q : \Z^2 \twoheadrightarrow G\) admits positive integers \(s, t\) with \(G \simeq \Z_s \times \Z_t\) and \(s t = V\), and for every \(N \in \Z\),
  \begin{equation}\label{eq:main-smith}
    D_N = \frac{s}{\gcd(s, \abs{N})} \cdot \frac{t}{\gcd(t, \abs{N})}.
  \end{equation}
  \item \emph{Spacing and counting from any nonempty cut:} There exist \(C > 0\) and \(L_0 > 1\) (so \(g > 0\)) such that under the same geometry bounds, for every \(N \in \Z\) and \(b \in \R\): if \(D_N \nmid d_b\), then \(H_N\) has an eigenvalue strictly inside \((b, b + g)\); and whenever \(d_b > 0\), every \(h \ge 0\) obeys
  \begin{equation}\label{eq:main-spacing}
    d_{b + h} \ge \min\bigl\{D_N,\; d_b + \lfloor h / g \rfloor\bigr\}.
  \end{equation}
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:main-orbit} requires no optical hypothesis, imposes no upper bound on the rank \(d_b\) or the bandwidth below \(b\), allows empty charge sectors (in fact parts~(1) and~(3) hold even if the on-site basis \(\sigma\) is empty), and never assumes a gap during flux threading. By contrast with exact full-spectrum degeneracies enforced by simultaneous translation and center-of-mass conservation~\cite{Seidel2005}, our orbit law assumes no center-of-mass conservation and applies across arbitrary vacant spectral cuts.

\begin{theorem}[Existence of the uniform Peierls limit and open-shell multiplicity]\label{thm:main-shells}
Fix a microscopic model \(A\).
\begin{enumerate}
  \item \emph{Unconditional existence:} For every translation-invariant algebraic state \(\omega\) on \(\Z^2\), every \(\nu > 0\), and every direction \(v \in \R^2\) with \(\norm{v}_\infty = 1\), the large-radius limit \(F_\nu(v) = \lim_{R \to \infty} F_{\nu, R}(v)\) exists and equals the limit of the per-cell full-current torus test evaluated in the restriction of \(\omega\) to Euclidean-nearest fundamental domains (with a common lexicographic tie rule) along any bounded-shape growing sequence.
  \item \emph{Superpolynomial open energy shells:} Let \(\{X_i\}\) be a sequence of torus samples of \(A\) with diverging shortest period \(\ell(q_i) \to \infty\) (no shape bound is required). For each \(i\), let \(\Omega_i \in \calH_{N_i} \cap \calH^{(k_i)}\) be a normalized reference vector of definite integer charge \(N_i\) and momentum \(k_i\), let \(\beta_i \in \R\) satisfy \(K_i := H_{N_i} - \beta_i \Id \ge 0\), and assume \(\Omega_i \in \mathcal{L}_{K_i}([0, \varepsilon_i])\) with \(\varepsilon_i \to 0\). Suppose \(\{\Omega_i\}\) converges locally on every fixed finite observable to a translation-invariant state \(\omega\) satisfying~\eqref{eq:ir-linear}. Then there exists \(c_* > 0\) such that for every \(E > 0\), \(\delta \in (0, 1/2)\), and \(d > 0\), all sufficiently large \(i\) satisfy simultaneously for every character \(k \in \Ghat_i\) admitting a representative \(u \in \R^2\) of \(k - k_i\) with \(\norm{u}_\infty \le c_* E\),
  \begin{equation}\label{eq:main-shell}
    \dim\Bigl(\mathcal{L}_{K_i}\bigl(((1-\delta)E,\,(1+\delta)E)\bigr) \cap \calH^{(k)}\Bigr) \ge V_i^d.
  \end{equation}
\end{enumerate}
\end{theorem}

In Theorem~\ref{thm:main-shells}(2), the slope \(c_*\) is chosen before \(E, \delta, d\), whereas the volume threshold may depend on \((E, \delta, d)\) and the sequence. Because \(\delta < 1/2\), the open shell lies strictly above energy zero and eventually excludes the entire ground-state subspace (since \(0 \le E_{0, N_i} - \beta_i \le \varepsilon_i < (1 - \delta) E\) for all sufficiently large \(i\)).

\begin{theorem}[Single-sector extensive counting without ground-state convergence]\label{thm:main-extensive}
Fix a microscopic model \(A\) and suppose that some translation-invariant energy-density minimizer \(\omega\) of \(A\) satisfies the infrared linear optical condition~\eqref{eq:ir-linear}. Then for every shape bound \(D > 0\) there exist \(a \in (0, 1)\) and \(c, B, u_0 > 0\) such that for every torus sample \(X\) of \(A\) with \(\ell(q) \ge L / D\) and every \(u \in (0, u_0]\) with \(L u \ge B\), there exists an integer charge \(q \in \Z\) satisfying
\begin{equation}\label{eq:main-extensive}
  \log \dim\Bigl(\mathcal{L}_K\bigl([a u V,\, u V]\bigr) \cap \ker(Q - q\Id)\Bigr) \ge c V u^{3/4},
\end{equation}
where \(K = H - E_0 \Id\). Equivalently, setting \(u = r^4\) with \(r_0 = u_0^{1/4}\), for every \(r \in (0, r_0]\) with \(L r^4 \ge B\), there exist an integer charge \(q \in \Z\) and a momentum character \(k \in \Ghat\) such that simultaneously
\begin{equation}\label{eq:main-window}
\begin{aligned}
  \log d_q &\ge c V r^3, \\
  \dim\Bigl(\mathcal{L}_K\bigl([a r^4 V,\, r^4 V]\bigr) \cap \ker(Q - q\Id) \cap \calH^{(k)}\Bigr)
  &\ge \exp(c V r^3 - \log V),
\end{aligned}
\end{equation}
where \(d_q = \dim(\mathcal{L}_K([a r^4 V, r^4 V]) \cap \ker(Q - q\Id))\).
\end{theorem}

A crucial feature of Theorem~\ref{thm:main-extensive} is that it assumes no local convergence of finite-volume periodic ground states to \(\omega\): even if finite-volume periodic boundary conditions energetically favor a competing ordered or insulating phase, the mere existence of one translation-invariant density minimizer \(\omega\) obeying~\eqref{eq:ir-linear} forces an extensive \(c V u^{3/4}\) logarithmic state count in every compatible torus.

For any torus sample \(X\), define the unshifted grand-canonical pressure, Gibbs entropy density, and cumulative microcanonical entropy density by
\begin{equation}\label{eq:thermo-defs}
  P_X(T) = \begin{cases}
    -E_0 / V, & T = 0, \\
    (T / V) \log \Tr \ee^{-H/T}, & T > 0,
  \end{cases}
  \qquad
  s_X(T) = -\frac{1}{V} \sum_j p_j(T) \log p_j(T),
\end{equation}
with Gibbs weights \(p_j(T) = \ee^{-E_j/T} / \sum_l \ee^{-E_l/T}\), and
\begin{equation}\label{eq:micro-entropy}
  \sigma_X(u) = \frac{1}{V} \log \dim \mathcal{L}_K\bigl([0, u V]\bigr).
\end{equation}

\begin{theorem}[Thermodynamic pressure and low-temperature entropy bounds]\label{thm:main-pressure}
Fix a microscopic model \(A\).
\begin{enumerate}
  \item \emph{Unconditional thermodynamic limit and variational principle:} Without any optical assumption, there exists a single convex function \(P : [0, \infty) \to \R\) such that for every shape bound \(D > 0\), every growing sequence \(\{X_i\}\) of bounded shape \(D\), and every fixed \(T \ge 0\), \(\lim_{i \to \infty} P_{X_i}(T) = P(T)\). Moreover, the minimum energy density over all translation-invariant algebraic states is attained and equals \(-P(0)\):
  \begin{equation}\label{eq:main-var}
    -P(0) = \min_{\omega\ \text{invariant}} \RePart \omega_{\mathrm{inc}_S}(h).
  \end{equation}
  \item \emph{Finite-size and thermodynamic pressure increments:} If some translation-invariant energy-density minimizer \(\omega\) satisfies~\eqref{eq:ir-linear}, then for every \(D > 0\) there exist \(c, B, T_0 > 0\) such that \(P_X(T) - P_X(0) \ge c T^4\) for every torus \(X\) with \(\ell(q) \ge L / D\) and every \(T \in (0, T_0]\) with \(L T^4 \ge B\). In the thermodynamic limit, there exist \(c', T_0' > 0\) such that for all \(T \in (0, T_0']\),
  \begin{equation}\label{eq:main-T4}
    P(T) - P(0) \ge c' T^4,
    \qquad
    P'_+(T) \ge P'_-(T) \ge c' T^3,
  \end{equation}
  where \(P'_-(T)\) and \(P'_+(T)\) denote the left and right derivatives of \(P\) at \(T\).
  \item \emph{Gibbs and microcanonical entropy densities:} Under the same hypothesis, for every \(D > 0\) and every growing sequence \(\{X_i\}\) of bounded shape \(D\),
  \begin{equation}\label{eq:main-entropies}
    \liminf_{i \to \infty} s_{X_i}(T) \ge c' T^3 \quad (T \in (0, T_0']),
    \qquad
    \liminf_{i \to \infty} \sigma_{X_i}(u) \ge c_1 u^{3/4} \quad (u \in (0, u_0]),
  \end{equation}
  with \(c_1, u_0 > 0\) depending on \(A\) and \(D\) (and \(c', T_0'\) independent of \(D\)).
\end{enumerate}
\end{theorem}

\subsection{Organization}\label{subsec:org}

Section~\ref{sec:orbit} proves the rank-free momentum orbit law, the Smith normal form orbit-size formula, and the spectral spacing bound (Theorem~\ref{thm:main-orbit}). Section~\ref{sec:optics} constructs the compact-time Neumann approximants of the uniform Peierls kernel, proves unconditional existence of the plane optical response (Theorem~\ref{thm:main-shells}(1)), and develops the longitudinal Ward identity, dipole-preserving stencils, and half-disk analytic continuation. Section~\ref{sec:shells} establishes superpolynomial open-shell multiplicities via three-step screening of low-energy reference vectors and discrete momentum decompositions (Theorem~\ref{thm:main-shells}(2)). Section~\ref{sec:extensive} derives local ground-state stability of an arbitrary plane density minimizer via two-Kraus Cayley perturbations, transfers resolvent-saturated charge packets to arbitrary bounded-shape target tori, and proves the single-sector extensive count (Theorem~\ref{thm:main-extensive}). Section~\ref{sec:pressure} constructs the shape-independent thermodynamic pressure, proves the zero-temperature variational identity, and deduces the quartic pressure increment and cubic entropy bounds via Boltzmann supporting lines (Theorem~\ref{thm:main-pressure}). Section~\ref{sec:discussion} discusses physical implications, comparisons with standard metallic and superfluid scaling laws, and scope limitations. Appendix~\ref{app:verification} summarizes the accompanying Lean~4.36.0 formalization (available at \url{https://github.com/takkyu2/holsm-counting-lean}, Zenodo DOI \url{https://doi.org/10.5281/zenodo.25667914}) and provides a complete declaration concordance.

\section{Rank-Free Momentum Multiplicities Below Gapped Cuts}\label{sec:orbit}

In this section we prove Theorem~\ref{thm:main-orbit}. Unlike flux-threading arguments that track a ground-state subspace along a continuous loop of twisted Hamiltonians~\cite{Oshikawa2000,Yao2020}, and unlike spectral-index theorems that assume a fixed finite rank and bounded energy spread below the gap~\cite{Bachmann2021}, every unitary in our proof is built directly from the zero-flux Hamiltonian \(H\).

\subsection{Abstract fixed-charge tori and Smith orbit factors}\label{subsec:abstract-orbit}

It is convenient to state the rank-free orbit law first at the level of an abstract fixed-charge sector, which also accommodates size-dependent local terms with uniform bounds.

\begin{definition}[Abstract fixed-charge torus]\label{def:fixed-torus}
Let \(q : \Z^2 \twoheadrightarrow G\) be a surjective homomorphism onto a finite abelian group \(G\), let \(E\) be a nontrivial finite-dimensional complex Hilbert space, let \(\tau : G \to \mathcal{U}(E)\) be a unitary representation of \(G\) (\(\tau_0 = \Id\), \(\tau_{z+w} = \tau_z \tau_w\)), and let \(h, n : G \to \mathcal{B}(E)\) be families of Hermitian operators. Given \(N \in \Z\) and \(M > 0\), the data \((q, \tau, h, n)\) form an \emph{abstract fixed-charge torus with bound \(M\)} if \(\ell(q) \ge L / M\) and for all \(z, i, j \in G\):
\begin{enumerate}
  \item \(\tau_z h_i = h_{z+i} \tau_z\) and \(\tau_z n_i = n_{z+i} \tau_z\);
  \item \(\norm{h_i} \le M\) and \(\norm{n_i} \le M\);
  \item whenever \(\norm{u}_\infty > M\) for every \(u \in \Z^2\) with \(q(u) = i - j\), both \([h_i, h_j] = 0\) and \([h_i, n_j] = 0\);
  \item \([n_i, n_j] = 0\), \(\ee^{2\pi\ii n_i} = \Id\), and \(\sum_{x \in G} n_x = N \Id\).
\end{enumerate}
\end{definition}

For \(H = \sum_{x \in G} h_x\), we say that an interval \((b, b + g)\) is \emph{vacant} for \(H\) if every nonzero eigenvector \(H \psi = t \psi\) satisfies \(t \le b\) or \(t \ge b + g\). On an energy set \(I \subset \R\), we say that \((H, \tau, N)\) obeys the \emph{orbit law} on \(I\) if the momentum-resolved dimensions \(m_I(k) = \dim(\mathcal{L}_H(I) \cap \calH^{(k)})\) satisfy \(m_I(k) = m_I(k + N p)\) for all \(k, p \in \Ghat\), the orbit size \(D_N = \abs{N \Ghat}\) divides \(\dim \mathcal{L}_H(I)\), and \(\gcd(N, V) = 1\) implies \(m_I(k) = m_I(l)\) for all \(k, l \in \Ghat\).

\begin{theorem}[Abstract rank-free orbit law]\label{thm:abstract-orbit}
For every \(M > 0\), there exist constants \(C, L_0 > 0\) such that for every abstract fixed-charge torus \((q, \tau, h, n)\) with bound \(M\) and \(L = \sqrt{\abs{G}} \ge L_0\), setting \(g = C (\log L) / L\), whenever \((b, b + g)\) is vacant for \(H = \sum_{x \in G} h_x\), the orbit law holds on \((-\infty, b]\), and also on \((a, b]\) for every \(a \le b\) such that \((a, a + g)\) is vacant.
\end{theorem}

To obtain Theorem~\ref{thm:main-orbit}(1) from Theorem~\ref{thm:abstract-orbit}, compress each \(h_x\), each \(n_x = \sum_{a \in \mathcal{I}} n_{x,a}\), and each translation \(U_z\) orthogonally to the exact charge eigenspace \(\calH_N = \ker(Q - N\Id)\). Because every \(h_x\), \(n_{x,a}\), and \(U_z\) commutes with \(Q\), orthogonal compression to \(\calH_N\) is a \(*\)-homomorphism on the algebra generated by these operators that is contractive and hence preserves the stated operator-norm bounds, Hermiticity, charge integrality, and commutation relations with a uniform bound \(M = 2 J + J^2\) determined solely by the model \(A\) and shape bound \(D\). Empty charge sectors (\(\dim \calH_N = 0\)) satisfy the orbit law trivially with all multiplicities equal to zero, so Theorem~\ref{thm:main-orbit}(1) requires no nonemptiness assumption on \(\calH_N\).

Before proving Theorem~\ref{thm:abstract-orbit}, we record the exact arithmetic formula for the orbit size \(D_N = \abs{N \Ghat}\).

\begin{proposition}[Smith normal form of the orbit size]\label{prop:smith}
Let \(G\) be a finite abelian group and \(N \in \Z\).
\begin{enumerate}
  \item \(\abs{N \Ghat} = \abs{N G}\), where \(N G = \{N x : x \in G\}\).
  \item If \(G \simeq \Z_s \times \Z_t\) with \(s, t \ge 1\), then \(D_N = (s/\gcd(s,\abs{N}))(t/\gcd(t,\abs{N}))\).
  \item Every surjective homomorphism \(q : \Z^2 \twoheadrightarrow G\) onto a finite abelian group admits positive integers \(s, t\) with \(G \simeq \Z_s \times \Z_t\), \(s t = \abs{G}\), and~\eqref{eq:main-smith} for all \(N \in \Z\). In particular, if \(q(\ell, 1) = 0\) for some \(\ell \in \Z\), then \(G\) is cyclic and \(D_N = V / \gcd(V, \abs{N})\).
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), restricting any preimage character \(\chi\) of \(N \chi \in N \Ghat\) to the subgroup \(N G \le G\) defines an injection \(N \Ghat \hookrightarrow \widehat{N G}\), because \(\chi_1(N z) = \chi_2(N z)\) for all \(z \in G\) is equivalent to \(N \chi_1 = N \chi_2\); hence \(\abs{N \Ghat} \le \abs{\widehat{N G}} = \abs{N G}\). Applying the same inequality to \(\Ghat\) and using Pontryagin biduality \(\widehat{\Ghat} \simeq G\) gives the reverse bound \(\abs{N G} = \abs{N \widehat{\Ghat}} \le \abs{N \Ghat}\). For a cyclic group of order \(m\), \(N \Z_m\) has order \(m / \gcd(m, \abs{N})\); multiplicativity under direct products yields~(2). For~(3), the kernel \(K = \ker q\) is a finite-index subgroup of \(\Z^2\), so its Smith normal form yields positive integers \(s, t\) with \(\Z^2 / K \simeq \Z_s \times \Z_t\), hence \(s t = \abs{G}\) and~\eqref{eq:main-smith}. When \(q(\ell, 1) = 0\), every \((i, j) \in \Z^2\) equals \((i - j \ell)(1, 0) + j(\ell, 1)\), so \(q(1, 0)\) generates \(G\).
\end{proof}

Note that~\eqref{eq:main-smith} uses the exact integer charge \(N\) of the finite torus, not a limiting filling fraction.

\subsection{Repeated finite-time filtering and edge separation}\label{subsec:filter}

Combining spectral filtering with spatial locality traces back to quasi-adiabatic continuation~\cite{HastingsWen2005} and quasi-local spectral flows for isolated spectral projections~\cite{Bachmann2012}; here we work directly with repeated finite-time averages of a single zero-flux Hamiltonian. Fix a bound \(M > 0\) and absorb the geometric and local-norm parameters into a single scale \(J = 10^{20} + 40 M\), together with the shifted local-term and neighborhood bound \(\Lambda = 6 J^3 + 2 J + J(1 + J)^2\). For \(L \ge 8 M\), choose shortest lifts \(d : G \to \Z^2\) in the maximum norm; the shape bound \(\ell(q) \ge L / M\) guarantees that the effective transverse length \(\mathcal{B} = V / (1 + \max_x \norm{d(x)}_\infty)\) satisfies \(\mathcal{B} \ge L / J\).

Consider an initial interval \((-\infty, b]\) with \((b, b + g)\) vacant for \(H\), and let \(P = \ind{(-\infty, b]}(H)\) be the orthogonal spectral projection onto \(\mathcal{L}_H((-\infty, b])\). Since \(\norm{H} \le V J\), if \(b < -V J\) then \(P = 0\) and the orbit law is trivial. Otherwise, shifting each local term \(h_x\) to \(h_x + J \Id\) (which changes no commutators, shifts all eigenvalues uniformly by \(V J\), keeps each shifted local norm and neighborhood bound within \(\Lambda\), and preserves all eigenspaces) produces a Hermitian operator, still denoted \(H\), satisfying
\begin{equation}\label{eq:cut-def}
  \norm{H P} \le b', \qquad b' \ge 0, \qquad
  \ip{\psi}{H \psi} \ge (b' + g)\norm{\psi}^2 \quad (\forall \psi \in \ker P),
\end{equation}
where \(b' = b + V J\). Notice that the upper spectral gap \(g\) is unchanged and no bound on \(\mathrm{rank}(P)\) or \(b'\) enters the following contraction lemma.

\begin{lemma}[Dimension-free Sylvester contraction]\label{lem:sylvester}
Assume~\eqref{eq:cut-def} with \(g > 0\).
\begin{enumerate}
  \item Every operator \(Y\) with \(P Y = 0\) and \(Y P = Y\) satisfies \(g \norm{Y} \le \norm{[H, Y]}\).
  \item For every \(T > 0\) with \(T g \ge 4\), every operator \(X\), and every integer \(k \ge 0\), the \(k\)-fold iterated uniform time average \(\calM_T^{(k)} X\), defined inductively by \(\calM_T^{(0)} X = X\) and
  \begin{equation}\label{eq:time-avg}
    \calM_T^{(k+1)} X = \frac{1}{T} \int_0^T \ee^{\ii s H} \bigl(\calM_T^{(k)} X\bigr) \ee^{-\ii s H}\,\dd s,
  \end{equation}
  satisfies
  \begin{equation}\label{eq:offdiag-decay}
    \bigl\|(\Id - P)\bigl(\calM_T^{(k)} X\bigr) P\bigr\| \le 2^{-k} \norm{X}.
  \end{equation}
  In particular, if \(X = X^\dagger\), then \(\norm{[P, \calM_T^{(k)} X]} \le 2^{1 - k} \norm{X}\).
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), if \(P \psi = 0\) then \(\norm{\psi}\norm{H\psi} \ge \ip{\psi}{H\psi} \ge (b' + g)\norm{\psi}^2\), so \(\norm{H\psi} \ge (b' + g)\norm{\psi}\). Applying this to \(\psi = Y\phi \in \ker P\) gives \(\norm{H Y} \ge (b' + g)\norm{Y}\), whereas \(\norm{Y H} = \norm{Y (H P)} \le b' \norm{Y}\) since \([P, H] = 0\) and \(Y P = Y\). The reverse triangle inequality gives \(\norm{[H, Y]} \ge \norm{H Y} - \norm{Y H} \ge g \norm{Y}\).

For~(2), set \(Y_k = (\Id - P)(\calM_T^{(k)} X) P\). Because \(P\) commutes with \(H\), \(Y_{k+1} = \calM_T^{(1)} Y_k\). Integrating \(\frac{\dd}{\dd s} (\ee^{\ii s H} Y_k \ee^{-\ii s H}) = \ii [H, \ee^{\ii s H} Y_k \ee^{-\ii s H}]\) over \([0, T]\) gives
\[
  \bigl\|[H, Y_{k+1}]\bigr\| = \frac{1}{T}\bigl\|\ee^{\ii T H} Y_k \ee^{-\ii T H} - Y_k\bigr\| \le \frac{2}{T}\norm{Y_k}.
\]
Combining this with~(1) yields \(\norm{Y_{k+1}} \le \frac{2}{T g} \norm{Y_k} \le \half \norm{Y_k}\), and induction gives~\eqref{eq:offdiag-decay}. For Hermitian \(X\), \([P, \calM_T^{(k)} X] = Y_k^\dagger - Y_k\), giving the final bound.
\end{proof}

To localize \(\calM_T^{(k)}\) spatially without introducing a dimension factor, we use a Lieb--Robinson propagation bound~\cite{Lieb1972} formulated directly in terms of noncommuting pairs of local generators, as in the commutativity-graph approach~\cite{Wang2020}. For skew-adjoint generators \(\{X_i\}_{i \in \Lambda}\) with \(\sum_{i \in \Lambda} X_i = \ii H\), \(\norm{X_i} \le J\), neighbor sets \(N_i\) of cardinality \(\le L_0\) covering all noncommuting pairs, and a distance function \(d_i\) dropping by at most \(R\) across each neighbor step, a distance-weighted maximum and Gr\"onwall's inequality give
\begin{equation}\label{eq:lr-cone}
  \bigl\|[X_i,\, \ee^{t \sum_{j \in \Lambda} X_j} B\, \ee^{-t \sum_{j \in \Lambda} X_j}]\bigr\|
  \le 2 J^2 \min\bigl\{1,\, \exp(v_{\mathrm{LR}} t - d_i)\bigr\},
  \qquad v_{\mathrm{LR}} = 2 J L_0 \ee^R,
\end{equation}
for all \(t \ge 0\) and every probe \(B\) with \(\norm{B} \le J\) commuting with all \(X_i\) having \(d_i > 0\).

Now require \(L \ge \max(96 J^2, 64 \Lambda)\), and pick a short primitive winding character \(p \in \Ghat\) with representative norm at most \(3 J / \mathcal{B} \le 1 / 32\) and an angular coordinate \(s : G \to [0, L)\) modulo \(L\). Consider the strip charge \(Q_{\mathrm{strip}}(u) = \sum_{u \le s(i) < L/2} n_i\) for \(u \in [0, L/32]\). Because \(n_i\) commutes with every distant \(h_j\) and with all \(n_j\), the bulk of the strip commutes with \(H\) except within distance \(\Lambda\) of the two strip edges \(s \approx u\) and \(s \approx L/2\). Restricting the dynamics of \(\calM_T^{(k)} Q_{\mathrm{strip}}(u)\) to two disjoint neighborhoods around those two edges produces commuting unitaries \(U_u(t)\) (localized near \(s = u\)) and \(Z(t)\) (localized near \(s = L/2\)), where the buffer charges in the strip interior contribute an exact commuting phase via charge conservation. By Lemma~\ref{lem:sylvester}(2) and~\eqref{eq:lr-cone} with \(v_{\mathrm{LR}} = 2 \Lambda^2 \ee^{\Lambda}\), uniformly for \(t \in [0, 2\pi]\) and \(u \in [0, L/32]\),
\begin{equation}\label{eq:pair-motion}
  \bigl\|(U_u(t) Z(t)) P (U_u(t) Z(t))^\dagger - \ee^{\ii t Q_{\mathrm{strip}}(u)} P \ee^{-\ii t Q_{\mathrm{strip}}(u)}\bigr\|
  \le \varepsilon,
\end{equation}
where \(\varepsilon = 2\pi(2 V \Lambda 2^{-k} + 2\,\mathrm{tail}(\Lambda, V, L, k T))\) with \(\mathrm{tail}(\Lambda, V, L, t) = 2 V^2 \Lambda^2 t \exp(v_{\mathrm{LR}} t - L/32)\) sums the spectral filtering error and the Lieb--Robinson tail over the total time horizon \(k T\). At \(t = 2\pi\), charge integrality \(\ee^{2\pi\ii n_i} = \Id\) eliminates the bare strip rotation completely, yielding
\begin{equation}\label{eq:end-comm}
  \bigl\|[P,\, U_0(2\pi) Z(2\pi)]\bigr\| \le \varepsilon.
\end{equation}
Crucially, because the supports of \(U_0(t)\) and \(Z(t)\) are strictly separated by more than the interaction range, we also have the exact algebraic identities
\begin{equation}\label{eq:edge-sep}
  \bigl[U_0(t),\, Z(t)\bigr] = 0,
  \qquad
  \bigl[Z(t),\, U_0(t)^\dagger H U_0(t) - H\bigr] = 0.
\end{equation}

Choosing \(C = 64 \cdot 132 (1 + v_{\mathrm{LR}})\) (absorbed into the model constant), \(g \ge C (\log L) / L\), \(T = 4 / g\), \(k = \lceil 32 \log L \rceil\), \(r = L^{-4}\), and \(M_{\mathrm{tel}} = \lceil L^4 \rceil\) makes \((1 + v_{\mathrm{LR}}) k T \le L/64\) and yields \(\varepsilon \le L^{-8}\) for all sufficiently large \(L\).

\subsection{Two-edge energy telescoping and momentum transport}\label{subsec:telescoping}

Write \(U = U_0(2\pi)\), \(Z = Z(2\pi)\), \(W = U Z\), and \(\calE(\psi) = \ip{\psi}{H\psi}\). Standard arguments would replace \(W\) by a polar unitary preserving \(P\), or sum energy changes over a basis of \(\ran P\), which fails when \(\mathrm{rank}(P)\) grows with \(V\). Instead, a single-vector telescoping identity rules out escape above the cut directly.

\begin{lemma}[No escape above the cut]\label{lem:no-escape}
Let \(P\) satisfy~\eqref{eq:cut-def} with \(P \ne \Id\), let \(B \ge \norm{H}\) with \(b' + g \le B\), and let \(U, Z\) be unitaries obeying~\eqref{eq:edge-sep} and \(\norm{[P, U Z]} \le \varepsilon\). Suppose \(r \ge 0\) and \(M_{\mathrm{tel}} \in \Nat\) satisfy \(6 B (r + M_{\mathrm{tel}} \varepsilon) \le g / 2\) and \(4 B < M_{\mathrm{tel}} g\). Then every unit vector \(x\) with \(P x = x\) obeys \(\norm{P U x} > r\).
\end{lemma}

\begin{proof}
Because \(U\) and \(Z\) commute and \(Z\) commutes with \(U^\dagger H U - H\), for every integer \(j \ge 0\),
\begin{equation}\label{eq:telescope}
\begin{aligned}
  \calE(U^{j+1} x) - \calE(U^j x)
  &= \ip{U^j x}{(U^\dagger H U - H) U^j x} \\
  &= \ip{Z^j U^j x}{(U^\dagger H U - H) Z^j U^j x}
  = \calE(W^j U x) - \calE(W^j x).
\end{aligned}
\end{equation}
Suppose for contradiction that \(\norm{P U x} \le r\). Since \(\norm{[P, W^j]} \le j \varepsilon \le M_{\mathrm{tel}} \varepsilon\) for all \(0 \le j < M_{\mathrm{tel}}\), we have \(\norm{(\Id - P) W^j x} \le M_{\mathrm{tel}} \varepsilon \le r + M_{\mathrm{tel}} \varepsilon\) and \(\norm{P W^j U x} \le r + M_{\mathrm{tel}} \varepsilon\). By~\eqref{eq:cut-def}, a unit vector \(\phi\) with \(\norm{(\Id - P)\phi} \le \eta\) obeys \(\calE(\phi) \le b' + 2 B \eta\), while a unit vector \(\phi'\) with \(\norm{P \phi'} \le \eta\) obeys \(\calE(\phi') \ge b' + g - 4 B \eta\). Subtracting yields
\[
  \calE(U^{j+1} x) - \calE(U^j x)
  \ge g - 6 B(r + M_{\mathrm{tel}} \varepsilon)
  \ge \frac{g}{2}
  \qquad (0 \le j < M_{\mathrm{tel}}).
\]
Summing over \(j = 0, \dots, M_{\mathrm{tel}} - 1\) gives \(\calE(U^{M_{\mathrm{tel}}} x) - \calE(x) \ge M_{\mathrm{tel}} g / 2 > 2 B\), contradicting \(\abs{\calE(\psi)} \le B\) for unit vectors.
\end{proof}

To turn Lemma~\ref{lem:no-escape} into an exact momentum-resolved dimension equality, multiply \(U_0(t)\) by the linear charge ramp \(R(t) = \exp(\ii t \sum_{i \in G} (s(i) / L) n_i)\), forming the continuous unitary path \(F(t) = R(t) U_0(t)\) with \(F(0) = \Id\). For any short translation \(\tau_z\) with \(s(z) \le L/32\), the covariance of the strip and~\eqref{eq:pair-motion} show that \(P_t = F(t) P F(t)^\dagger\) satisfies \(\norm{[P_t, \tau_z]} \le 2 \varepsilon\). Expressing every group element \(i \in G\) as a word of length at most \(V\) in short shifts yields \(\norm{[P_t, \tau_i]} \le 2 V \varepsilon \le r / 2\) for all \(i \in G\) and \(t \in [0, 2\pi]\), hence also \(\norm{[P_t, Q_k]} \le r / 2\) for every exact momentum projection \(Q_k = V^{-1} \sum_{i \in G} \overline{k(i)} \tau_i\).

Along \(t \in [0, 2\pi]\), track subspaces \(W \subset \ran Q_k\) obeying \(\norm{(\Id - P_t) x} \le r \norm{x}\). Whenever \(\norm{P_{t'} - P_t} \le 1/4\), the map \(Q_k P_{t'}\) satisfies \(\norm{Q_k P_{t'} x} \ge \half \norm{x}\) on \(W\) and maps \(W\) into a subspace of \(\ran Q_k\) still obeying the tolerance \(r\). By connectedness of \([0, 2\pi]\), there is a subspace \(W_{\mathrm{end}} \subset \ran Q_k\) of dimension \(m_b(k)\) whose vectors satisfy \(\norm{(\Id - P_{2\pi}) x} \le r \norm{x}\). Applying \(R(2\pi)^\dagger\) shifts every momentum character by \(N p\) (since \(\tau_z R(2\pi)^\dagger = (N p)(z) R(2\pi)^\dagger \tau_z\) from \(\sum_i n_i = N \Id\)) and satisfies \(R(2\pi)^\dagger F(2\pi) = U_0(2\pi) = U\). For any unit vector \(x \in W_{\mathrm{end}}\), decomposing \(x = F(2\pi) y + w\) with \(P y = y\), \(\norm{w} \le r\), and \(\norm{y} \ge 1 - r\) gives, via Lemma~\ref{lem:no-escape} (applied with tolerance \(2 r\), or trivially when \(P = \Id\)),
\[
  \bigl\|P R(2\pi)^\dagger x\bigr\| \ge \norm{P U y} - r > 2 r (1 - r) - r > 0
\]
for \(r \le 1/4\). Hence \(P R(2\pi)^\dagger\) injects \(W_{\mathrm{end}}\) into \(\ran P \cap \calH^{(k + N p)}\), giving \(m_b(k) \le m_b(k + N p)\). Iterating around the finite cyclic orbit of \(N p\) in \(\Ghat\) forces exact equality \(m_b(k) = m_b(k + N p)\).

Finally, on any bounded-shape torus with \(L \ge 96 J^2\), every point in reciprocal space lies within \(\eta = J / \mathcal{B}\) of an allowed character; subdividing the segment to a lift of an arbitrary \(p \in \Ghat\) into steps of length at most \(\eta\) decomposes \(p\) into a finite sum of short primitive windings whose representatives each have norm at most \(3 J / \mathcal{B} \le 1/32\), each giving an \emph{exact} multiplicity equality with zero error accumulation upon composition. Summing \(m_b(k)\) over the \(N \Ghat\)-cosets shows \(D_N \mid d_b\), and \(\gcd(N, V) = 1\) forces \(N \Ghat = \Ghat\), making all \(m_b(k)\) equal. For an isolated band \((a, b]\) with both \((a, a + g)\) and \((b, b + g)\) vacant, subtracting \(m_a(k)\) from \(m_b(k)\) yields the orbit law on \((a, b]\), completing the proof of Theorem~\ref{thm:abstract-orbit} and Theorem~\ref{thm:main-orbit}(1).

\subsection{Spectral spacing in shrinking intervals}\label{subsec:spacing}

Theorem~\ref{thm:main-orbit}(3) follows directly from the divisibility law by contraposition and orthogonality. Take \(L_0' = \max(2, L_0) > 1\), so \(g = C (\log L) / L > 0\) whenever \(L \ge L_0'\). If \(D_N \nmid d_b\), then \((b, b + g)\) cannot be vacant, so \(H_N\) has an eigenvector \(x \ne 0\) with eigenvalue \(e \in (b, b + g)\). Because \(x\) is orthogonal to \(\mathcal{L}_{H_N}((-\infty, b])\) and lies in \(\mathcal{L}_{H_N}((-\infty, b + g])\), we get \(d_{b + g} \ge d_b + 1\) whenever \(0 < d_b < D_N\). By induction on \(n \in \Nat\), \(\min\{D_N, d_b + n\} \le d_{b + n g}\) whenever \(d_b > 0\); setting \(n = \lfloor h / g \rfloor\) and using monotonicity of \(t \mapsto d_t\) gives~\eqref{eq:main-spacing}.

As a concrete illustration, consider any bounded-shape torus of odd volume \(V\) with \(N = (V \pm 1)/2\). Since \(2 N - V = \pm 1\), \(\gcd(N, V) = 1\) and hence \(D_N = V\). If the ground state in sector \(N\) is nondegenerate (\(d_{E_{0,N}} = 1\)), then for every fixed \(\beta \in (0, 1)\) and all sufficiently large \(L\),~\eqref{eq:main-spacing} forces at least \(\lfloor L^{1 - \beta} / (C \log L) \rfloor\) strictly positive excitations (summed over momenta) within energy \(L^{-\beta}\) of the sector bottom.

\section{Uniform Peierls Response and Longitudinal Ward Structure}\label{sec:optics}

We now turn to the optical input~\eqref{eq:ir-linear}, proving unconditional existence of the plane Peierls response (Theorem~\ref{thm:main-shells}(1)) and converting the zero-momentum current response into finite-momentum density transfer bounds.

\subsection{Compact-time Neumann approximants and existence of the plane response}\label{subsec:neumann}

A central obstacle in defining the uniform Peierls response~\eqref{eq:F-nu-R} directly in an arbitrary translation-invariant algebraic state \(\omega\) is that the retarded Matsubara kernel \(k(z) = z / (1 + z^2)\) has an exponentially decaying rather than compactly supported Fourier transform. Naive scalar approximation of \(k(z)\) incurs an uncontrolled volume factor when applied to a sum of spatially distributed commutators. We bypass this via a compact-time Neumann series with strictly geometric operator-norm contraction.

Define the truncated one-sided exponential filter
\begin{equation}\label{eq:eta-def}
  \eta(z) = \int_0^1 \ee^{-t} \ee^{\ii t z}\,\dd t = \frac{1 - \ee^{-1} \ee^{\ii z}}{1 - \ii z},
  \qquad z \in \R.
\end{equation}
Because \(\abs{1 - \ee^{-1} \ee^{\ii z}} \in [\half, \tfrac{3}{2}]\), we have \(\tfrac{1}{4} \le (1 + z^2)\abs{\eta(z)}^2 \le 4\) for all \(z \in \R\). Setting
\begin{equation}\label{eq:residual}
  d(z) = 1 - \frac{(1 + z^2)\abs{\eta(z)}^2}{4}
  = \biggl(1 - \frac{1 + \ee^{-2}}{4}\biggr) + \frac{\ee^{-1}}{4}\bigl(\ee^{\ii z} + \ee^{-\ii z}\bigr),
\end{equation}
we obtain \(d(z) \in [0, 15/16]\) for every \(z \in \R\). Crucially, the three time-translation coefficients in~\eqref{eq:residual} are strictly positive and sum to at most \(15/16\). Define the compact-time approximants
\begin{equation}\label{eq:approx-kernel}
  k_n(z) = k(z)\bigl(1 - d(z)^n\bigr), \qquad n \in \Nat,
\end{equation}
which obey the recurrence \(k_{n+1}(z) - k_n(z) = \tfrac{1}{4} z \abs{\eta(z)}^2 d(z)^n\).

\begin{lemma}[Compact-time geometric contraction]\label{lem:neumann}
There exist universal constants \(T_0, C_0 > 0\) such that for every \(n \in \Nat\), the increment \(\Delta k_n(z) = k_{n+1}(z) - k_n(z)\) admits a real-time representation supported on \([-(T_0 + n),\, T_0 + n]\) with operator-norm multiplier constant at most \(C_0 (15/16)^n\). Moreover, for every positive semidefinite Hamiltonian \(H \ge 0\) and \(\nu > 0\), the induced quadratic forms obey
\begin{equation}\label{eq:neumann-sandwich}
  \bigl(1 - (15/16)^n\bigr)\, W_\nu(A) \le W_\nu^{(n)}(A) \le W_\nu(A),
\end{equation}
where \(W_\nu(A)\) and \(W_\nu^{(n)}(A)\) evaluate the spectral weights \(\nu k(E/\nu)\) and \(\nu k_n(E/\nu)\).
\end{lemma}

\begin{proof}
Since \(z \eta(z) = -\ii(\eta(z) - 1 + \ee^{-1}\ee^{\ii z})\) has time support in \([0, 1]\), \(\Delta k_0(z) = \tfrac{1}{4} z \eta(z)\eta(-z)\) has compact time support in \([-1, 1]\) with bounded \(L^1\) weight. Multiplying by \(d(z)\) convolves with the three nonnegative point masses in~\eqref{eq:residual}, enlarging the time support by \(1\) and multiplying the operator-norm bound by \(15/16\) at each step. The sandwich bound~\eqref{eq:neumann-sandwich} follows directly from \(0 \le d(z) \le 15/16\) on \([0, \infty)\).
\end{proof}

At any fixed \(\nu > 0\), the increment \(\Delta k_n(\ad_{H_R}/\nu)\) evolves \(A_{0,v}\) only up to real time \((T_0 + n)/\nu\). Inside the Lieb--Robinson light cone~\eqref{eq:lr-cone}, the number of interacting centers grows at most quadratically in \(n + 1\), while outside the enlarged cone the commutator decays exponentially in distance. Multiplying this polynomial spatial volume by the geometric factor \((15/16)^n\) gives a summable tail, uniform in the cutoff \(R\) and in the torus volume \(V\). Along any growing sequence \(\{X_i\}\) of bounded shape \(D\), restricting \(\omega\) to Euclidean-nearest fundamental domains (with a common lexicographic tie rule) leaves a boundary seam fraction \(O((R + J)J / L_i) \to 0\) at each fixed cutoff \(R\), so the torus cutoff response converges to \(F_{\nu, R}(v)\) as \(i \to \infty\). Comparing the full-current torus formula
\[
  F_{\nu, X_i}^{\mathrm{full}}(v) = \frac{1}{V_i} \RePart \omega_{\mathrm{dom}_i}\!\Bigl(
    \sum_{x \in G_i} D_{x,v} - \nu^{-1} \bigl[J_{X_i, v}^\dagger,\, k(\ad_{H_i}/\nu) J_{X_i, v}\bigr]
  \Bigr),
  \qquad J_{X_i, v} = \sum_{x \in G_i} A_{x, v},
\]
with its cutoff counterpart via the uniform geometric tail bound shows that their difference becomes arbitrarily small for all sufficiently large \(R\) and then all sufficiently large \(i\) (depending on \(R\)). Consequently, for every translation-invariant algebraic state \(\omega\), every \(\nu > 0\), and every \(\norm{v}_\infty = 1\):
\begin{enumerate}
  \item the cutoff sequence \(\{F_{\nu, R}(v)\}_{R > 0}\) is Cauchy and converges to a well-defined limit \(F_\nu(v)\) (proving Theorem~\ref{thm:main-shells}(1));
  \item along every growing sequence \(\{X_i\}\) of bounded shape \(D\), the unmasked per-cell full-current torus formula \(F_{\nu, X_i}^{\mathrm{full}}(v)\) converges to the exact same limit \(F_\nu(v)\).
\end{enumerate}
No stationarity or ground-state property of \(\omega\) enters this existence and equivalence theorem. When the expectation is instead taken in an exact periodic ground vector \(\Omega_i\) with \(K_i \Omega_i = 0\) (and \(\{E_j\}\) denotes the eigenvalues of the shifted Hamiltonian \(K_i\)), the full-current torus formula reduces to the standard Kubo--Lehmann representation~\cite{Kubo1957}
\begin{equation}\label{eq:lehmann}
  \frac{1}{V_i} \sum_{x \in G_i} \ip{\Omega_i}{D_{x,v}\Omega_i}
  - \frac{2}{V_i} \sum_j \frac{E_j}{\nu^2 + E_j^2}\,\bigl|\ip{j}{J_{X_i, v}\Omega_i}\bigr|^2,
\end{equation}
where zero-energy transitions drop out identically while the diamagnetic contact term remains; for a rigorous lattice treatment of the imaginary-frequency Kubo formula, diamagnetic term, and charge-conservation Ward identities, see~\cite{Giuliani2012}.

\subsection{Longitudinal Ward identity and dipole-preserving stencils}\label{subsec:ward}

For a positive semidefinite shifted Hamiltonian \(K \ge 0\) on a finite torus \(X\), define for any operator \(A\) and \(\nu > 0\) the symmetrized density-response quadratic form
\begin{equation}\label{eq:W-nu}
  W_\nu(A) = \sum_j \frac{E_j}{1 + (E_j/\nu)^2}\Bigl(\abs{\ip{j}{A\Omega}}^2 + \abs{\ip{j}{A^\dagger\Omega}}^2\Bigr),
\end{equation}
where \(\{E_j, \ket{j}\}\) is an eigenbasis of \(K\).

\begin{lemma}[Quasi-ground finite-volume Ward bound]\label{lem:ward}
For every positive semidefinite \(K \ge 0\), every \(\nu \in (0, 1]\), every operator \(A\), and every vector \(\Omega\),
\begin{equation}\label{eq:ward-bound}
  \Bigl|\nu^2\bigl(W_\nu(A) - \RePart\ip{\Omega}{[A^\dagger, [K, A]]\Omega}\bigr) + W_\nu([K, A])\Bigr|
  \le e(A) + e(A^\dagger),
\end{equation}
where \(e(B) = 3 \norm{B\Omega}\norm{B K \Omega} + \norm{B K \Omega}^2\).
\end{lemma}

\begin{proof}
For each eigenvalue \(E \ge 0\) and \(w_\nu(E) = E / (1 + (E/\nu)^2)\), the exact scalar identity \(\nu^2(w_\nu(E) - E) + E^2 w_\nu(E) = 0\) holds, along with \(0 \le w_\nu(E) \le 1\) and \(w_\nu(E) E \le 1\) for \(\nu \in (0, 1]\). Expanding \(K(B\Omega) - B(K\Omega) = [K, B]\Omega\) in the eigenbasis of \(K\) and applying Cauchy--Schwarz yields \(\abs{\nu^2(\sum_j w_\nu(E_j)\abs{\ip{j}{B\Omega}}^2 - \ip{B\Omega}{K B\Omega} + \RePart\ip{B\Omega}{B K\Omega}) + \sum_j w_\nu(E_j)\abs{\ip{j}{[K, B]\Omega}}^2} \le e(B)\). Summing over \(B = A\) and \(B = A^\dagger\) and using the algebraic expansion \(\RePart\ip{\Omega}{[A^\dagger, [K, A]]\Omega} = \ip{A\Omega}{K A\Omega} + \ip{A^\dagger\Omega}{K A^\dagger\Omega} - \RePart\ip{A\Omega}{A K\Omega} - \RePart\ip{A^\dagger\Omega}{A^\dagger K\Omega}\) gives~\eqref{eq:ward-bound}.
\end{proof}

When \(\Omega\) is an exact ground state (\(K\Omega = 0\)), the right-hand side of~\eqref{eq:ward-bound} vanishes identically. For quasi-ground states \(\Omega_i \in \mathcal{L}_{K_i}([0, \varepsilon_i])\) with \(\varepsilon_i \to 0\), Parseval's identity bounds the sum of \(e(n_p) + e(n_p^\dagger)\) over all Fourier charge modes \(p \in \Ghat_i\) by \(O(V_i (\norm{K_i \Omega_i} + \norm{K_i \Omega_i}^2)) = o(V_i)\). Because every fixed reciprocal ball \(B_\Delta(t v) \subset \Ghat_i\) of radius \(\Delta > 0\) contains a strictly positive fraction of \(\Ghat_i\) for large tori, taking the large-volume limit before shrinking \(\Delta \downarrow 0\) kills the quasi-ground error completely.

To handle arbitrary intracell orbital positions \(\rho_a \in \R^2\) cleanly inside discrete Fourier sums, we introduce the three-point barycentric stencil assigning weights
\begin{equation}\label{eq:stencil}
  w_a = \bigl(1 - \rho_{a,1} - \rho_{a,2},\; \rho_{a,1},\; \rho_{a,2}\bigr)
\end{equation}
at lattice offsets \((0, e_1, e_2)\). Although individual weights may be negative, \(\sum_{m} w_{a,m} = 1\) and \(\sum_m w_{a,m} z_m = \rho_a\) preserve both the monopole charge and both dipole components exactly, matching the orbital phase \(\ee^{-\ii q \cdot \rho_a}\) up to \(O(\norm{q}_\infty^2)\) whenever \(2 J \norm{q}_\infty \le 1\) and \(\Delta \le \norm{q}_\infty^2\). Writing
\[
  W_\nu(q, p) = W_\nu\!\Bigl(V^{-1/2} \sum_{x \in G} \sum_{a \in \mathcal{I}} p(-x)\,\ee^{-\ii q \cdot \rho_a} B_{a, x}\Bigr)
\]
for the phase-weighted Fourier charge mode at character \(p \in \Ghat_i\) (where \(B_{a, x}\) denotes the orbital charge at site \(x\), equal to \(n_{x, a}\) in the microscopic model) and summing~\eqref{eq:ward-bound} over a reciprocal mesh ball \(B_\Delta(t v)\) around \(t v\) (\(v \in \{e_1, e_2\}\)) shows that for every fixed small \(\nu > 0\) and \(\epsilon > 0\),
\begin{equation}\label{eq:ordered-ward}
  \biggl|\frac{1}{\abs{B_\Delta(t v)}} \sum_{p \in B_\Delta(t v)} W_\nu(t v, p) - t^2 F_\nu(v)\biggr| \le \epsilon t^2
\end{equation}
eventually holds (without asserting existence of individual bin limits) in the strict inner-to-outer order: volume \(V_i \to \infty\), then bin width \(\Delta \downarrow 0\), then wave number \(t \downarrow 0\), and finally imaginary frequency \(\nu \downarrow 0\).

\subsection{Complex continuation and positive energy transfer bands}\label{subsec:continuation}

To pass from the ordered long-wave limit~\eqref{eq:ordered-ward} to finite ratio \(p \sim \gamma r\), replace \(k(z)\) by the compact-time comparison weight \(z \abs{\eta(z)}^2\) (comparable to \(k(z)\) up to constants on all of \([0, \infty)\)). Along any cofinal ultrafilter in volume, finite-time propagation~\eqref{eq:lr-cone}, the quasi-ground-state assumption, and the axial infrared bounds~\eqref{eq:one-axis-opt} yield an even limiting response \(S_r(p) \ge 0\) (\(r \in (0, 1]\)) that admits a holomorphic continuation \(f(z)\) on the closed unit disk \(\abs{z} \le 1\) along every direction \(\norm{v}_\infty \le 1\) with growth \(\abs{f(z)} \le r^3 \exp(J/r)\). Factoring out the double zero at \(z = 0\) and applying the half-disk harmonic barrier \(\phi(z) = z^2 - 2\ii z\) together with a pole-weighted Schwarz estimate controls the quadratic variation in real momentum without logarithmic factors, yielding constants \(C, C', J' > 0\) such that for all \(r \in (0, 1]\), \(\norm{p}_\infty \le 1\), and \(\abs{t} \le 1\),
\begin{equation}\label{eq:scale-response}
  S_r(p) \le C(r + \norm{p}_\infty)\norm{p}_\infty^2,
  \qquad
  S_r(t e_1) \ge \biggl(\frac{r}{J'} - \frac{C' t^2}{r}\biggr) t^2.
\end{equation}
Upper bounds along both axes \(e_1, e_2\) control all directions in \(\R^2\), while a single positive lower slope along \(e_1\) already suffices to produce a strictly positive response at \(t = \gamma r\) for fixed small \(\gamma > 0\).

To eliminate both low-energy (\(E \ll r\)) and high-energy (\(E \gg r\)) spectral tails and single out \emph{strictly positive} energy transfers without assuming spatial inversion symmetry (so the negative-energy and positive-energy weights need not coincide), we evaluate the asymmetric compact-time multiplier
\begin{equation}\label{eq:minor-mult}
  \mu_\varepsilon(z) = z\bigl(z - \varepsilon(1 + z^2)\bigr)(1 + z)^2 \abs{\eta(z)}^6.
\end{equation}
Set \(M = M(J) \ge 2\) (the model-dependent calibration ratio), \(\varepsilon = 1 / (1024 M^2)\), and require \(M r \le 1\). Because \((1 + z)^2\) vanishes at \(z = -1\) and suppresses negative frequencies, while on \([0, \infty)\) the quadratic factor \(z - \varepsilon(1 + z^2)\) is strictly positive on an open interval contained in \((\varepsilon, 1/\varepsilon)\) (so \(\mu_\varepsilon(z) \le 0\) for all \(z \ge 0\) outside \([\varepsilon, 1/\varepsilon]\)), we pick a smooth filter \(g\) with \(g = 1\) on \([\varepsilon, 1/\varepsilon]\) and \(\operatorname{supp} g \subset [a, b] \subset (0, \infty)\). Comparing three frequency scales \(r/M, r, M r\) bounds the symmetrized signed limiting response \(P_r\) from below at \(y = \gamma r e_1\) by
\begin{equation}\label{eq:signed-anchor}
  \Phi = P_r(y) + P_r(-y) \ge 32 c r^3,
  \qquad y = \gamma r e_1,
\end{equation}
with parameters \(a, b, \gamma, c, \rho > 0\) fixed once and for all before choosing any target energy shell.

\section{Superpolynomial Multiplicity in Open Energy Shells}\label{sec:shells}

In this section we prove Theorem~\ref{thm:main-shells}(2) together with its more general sector-level form requiring only a single axial lower slope.

\subsection{Sector-level and microscopic formulations}\label{subsec:shell-formulations}

Consider a sequence of periodic fixed-charge sectors \(\mathcal{C}_i\) on arbitrary finite quotients \(q_i : \Z^2 \twoheadrightarrow G_i\) with shortest-lift displacements \(d_i\), shortest periods \(\ell(q_i) \ge 3\) (which holds eventually once \(\ell(q_i) \to \infty\), so finitely many initial terms may be discarded), and \(\ell(q_i) \to \infty\) (with no shape bound \(D\)). Fix a finite orbital index set \(\mathcal{I}\) and fixed intracell positions \(\rho_a \in \R^2\) independent of \(i\). Each sector \(\mathcal{C}_i\) consists of a finite-dimensional complex Hilbert space \(E_i\), a unitary translation representation \(\tau_i : G_i \to \mathcal{U}(E_i)\), and translation-covariant Hermitian local interaction terms \(h_x\) together with commuting Hermitian integer orbital charges \(B_{a, x}\) (\(\ee^{2\pi\ii B_{a, x}} = \Id\)), all uniformly bounded in norm by \(J\). We assume fixed total charge \(\sum_{a, x} B_{a, x} = N_i \Id\) (\(N_i \in \Z\)), finite range \([h_x, h_y] = [h_x, B_{a, y}] = 0\) whenever \(\norm{d_i(x - y)}_\infty > J\), a positive semidefinite shifted Hamiltonian \(K_i = \sum_x h_x + c_i \Id \ge 0\), and a normalized reference vector \(\Omega_i \in E_i\) of definite momentum \(k_i\) (\(\tau_{i, z} \Omega_i = k_i(z) \Omega_i\)) obeying \(\Omega_i \in \mathcal{L}_{K_i}([0, \varepsilon_i])\) with \(\varepsilon_i \to 0\).

To form the abstract cutoff Kubo test \(X(R, \nu, v, i)\) in \(\Omega_i\), define at each center \(j \in G_i\) the local Peierls polarization
\[
  Y_j = -\ii \sum_{k : \norm{d_i(k - j)}_\infty \le J} \sum_{a \in \mathcal{I}}
    \bigl(v \cdot (d_i(k - j) + \rho_a)\bigr)\, B_{a, k},
\]
the local current \(A_j = [h_j, Y_j]\), and the cutoff Hamiltonian \(H_{j, R} = \sum_{k : \norm{d_i(k - j)}_\infty \le R} h_k\), and take the volume average over \(j \in G_i\) of the real part of the expectation in \(\Omega_i\) of the contact term \([Y_j^\dagger, A_j]\) minus the retarded commutator \(\nu^{-1} \sum_{l : \norm{d_i(l - j)}_\infty \le R} [A_l^\dagger, k(\ad_{H_{j, R}}/\nu) A_j]\). We say that \(X\) satisfies the \emph{one-axis infrared optical condition} if there exist a function \(F(\nu, v)\) and a constant \(K > 0\) such that:
\begin{enumerate}
  \item for all sufficiently small \(\nu > 0\), \(v \in \{e_1, e_2\}\), and \(\epsilon > 0\), one has \(\abs{X(R, \nu, v, i) - F(\nu, v)} \le \epsilon\) for all sufficiently large \(R\) and all sufficiently large \(i\) depending on \(R\) (thermodynamic limit before cutoff removal);
  \item for all sufficiently small \(\nu > 0\),
  \begin{equation}\label{eq:one-axis-opt}
    \frac{\nu}{K} \le F(\nu, e_1) \le K \nu,
    \qquad
    F(\nu, e_2) \le K \nu.
  \end{equation}
\end{enumerate}

\begin{theorem}[Sector-level open-shell multiplicity]\label{thm:torus-shell}
Under the abstract sector hypotheses above and the one-axis infrared optical condition~\eqref{eq:one-axis-opt} with \(\ell(q_i) \to \infty\) and \(\Omega_i \in \mathcal{L}_{K_i}([0, \varepsilon_i])\), \(\varepsilon_i \to 0\), there exists \(c_* > 0\) such that for every \(E > 0\), \(\delta \in (0, 1/2)\), and \(d > 0\), all sufficiently large \(i\) satisfy simultaneously for every \(k \in \Ghat_i\) admitting a vector \(u \in \R^2\) with \(\norm{u}_\infty \le c_* E\) and \((k - k_i)(x) = \ee^{\ii u \cdot d_i(x)}\) for all \(x \in G_i\),
\begin{equation}\label{eq:torus-shell}
  \dim\Bigl(\mathcal{L}_{K_i}\bigl(((1-\delta)E,\,(1+\delta)E)\bigr) \cap \calH^{(k)}\Bigr) \ge V_i^d.
\end{equation}
\end{theorem}

Theorem~\ref{thm:main-shells}(2) follows immediately from Theorem~\ref{thm:torus-shell}: when a microscopic sequence \(\{\Omega_i\}\) converges on every fixed finite observable to a translation-invariant state \(\omega\) satisfying~\eqref{eq:ir-linear}, the two-sided infrared bounds on \(e_1, e_2\) imply~\eqref{eq:one-axis-opt}; the microscopic momentum condition \((k - k_i)(q_i(z)) = \ee^{\ii u \cdot z}\) for all \(z \in \Z^2\) implies \((k - k_i)(x) = \ee^{\ii u \cdot d_i(x)}\) for all \(x \in G_i\) since \(q_i(d_i(x)) = x\); and ordinary local convergence transfers the plane cutoff test \(F_{\nu, R}(v)\) to the finite-volume torus test \(X(R, \nu, v, i)\) at each fixed \(R \ge 0\) and \(\nu > 0\) once \(\ell(q_i) \ge \max(8 J, 3(R + J))\). (A direct Lehmann-sum corollary also holds when \(\Omega_i\) are exact ground vectors and the full-current Lehmann sum~\eqref{eq:lehmann} converges directly at small \(\nu > 0\) with the infrared bounds along both axes.)

\subsection{Three-step spectral screening on a single reference vector}\label{subsec:screening}

To prove Theorem~\ref{thm:torus-shell} without assuming that the limiting state is pure or clustering (so expectations of products need not factorize), we work directly on a single reference vector \(\Omega_i\) using bounded spectral filters of local commutator observables.

At the fixed transfer band \([a r, b r] \subset (0, \infty)\) obtained in Section~\ref{subsec:continuation}, write \(A = A_{p, r}\) for the band-filtered density operator at discrete momentum \(p \in \Ghat_i\) (normalized so that its Hermitian commutator monitor
\[
  M_{p, r} = [A^\dagger, A] = A^\dagger A - A A^\dagger
\]
is uniformly bounded, though not positive semidefinite in general, and almost commutes with other band and signed-response operators up to \(O(L_i^{-1})\)). Choose a smooth, exactly normalized two-outcome spectral partition \(f_0^2 + f_1^2 = 1\) separating eigenvalues of \(M_{p, r}\) relative to the threshold \(d_* = c r^2 / 512\), where \(f_0(M_{p, r})\) retains the active component and \(f_1(M_{p, r})\) discards the low-weight component (supported where \(M_{p, r} \le 2 d_*\)).

Because the commutator of \(f_0(M_{p, r})\) with the signed-response operator \(r [n_p^\dagger, \mu_\varepsilon(\ad_{K_i}/r) n_p]\) (and with the nonnegative comparison operator for \(S_r\)) vanishes as \(L_i \to \infty\), for any low-energy sequence \(\{v_i\}\) obeying \(\norm{v_i} \le 1\) and \(\ip{v_i}{K_i v_i} \to_{\mathcal{U}} 0\) along a cofinal ultrafilter \(\mathcal{U}\), splitting \(v_i\) into \(v_i^{(0)} = f_0(M_{p, r}) v_i\) and \(v_i^{(1)} = f_1(M_{p, r}) v_i\) preserves both the limiting signed response~\eqref{eq:signed-anchor} and the nonnegative comparison response \(S_{r, v}(q)\) additively:
\[
  \Phi(v_i^{(0)}) + \Phi(v_i^{(1)}) = \Phi(v_i),
  \qquad
  S_{r, v^{(0)}}(q) + S_{r, v^{(1)}}(q) = S_{r, v}(q) \qquad (\forall q \in \R^2).
\]
In particular, the domination property \(S_{r, v}(q) \le S_{r, \Omega}(q)\) (for all \(q \in \R^2\)) holds trivially at \(v = \Omega\) and is inherited by both branches at every screening step. On the discarded branch \(v_i^{(1)}\), the spectral cutoff caps the monitor expectation by \(2 d_*\), so the corresponding signed response at the monitored momentum is capped by \(128 r (2 d_*) = c r^3 / 2\); combined with the inherited domination \(S_{r, v^{(1)}} \le S_{r, \Omega}\), the calibration inequality caps \(\Phi(v_i^{(1)}) \le 4 c r^3\) whenever the momentum \(p\) lies within \(\rho r\) of \(\pm \gamma r e_1\). Starting from \(\Phi(\Omega_i) \ge 32 c r^3\), applying this screening successively at three momentum points converging to
\begin{equation}\label{eq:three-momenta}
  y = \gamma r e_1, \qquad z - y, \qquad -y \qquad (\norm{z}_\infty \le \rho r)
\end{equation}
incurs a total loss of at most \(12 c r^3\), leaving at least \(20 c r^3 > 0\) on the jointly screened vector \(Y_i \Omega_i := f_0(M_{p_3, r}) f_0(M_{p_2, r}) f_0(M_{p_1, r}) \Omega_i\). Because the signed-response operator has uniformly bounded norm \(B\), this forces a strictly positive lower bound \(b_0 > 0\) on \(\norm{Y_i \Omega_i}^2\) along the ultrafilter, with zero clustering or purity assumptions.

\subsection{Discrete momentum decomposition and open-shell crossing}\label{subsec:crossing}

Fix \(E > 0\), \(\delta \in (0, 1/2)\), and \(d > 0\). Choose an integer \(m > \max\{d,\, M E / (8 b),\, 1/\delta\}\) so that the frequency scale
\begin{equation}\label{eq:shell-tuning}
  r = \frac{E}{8 b (m + 1)},
  \qquad
  c_* = \frac{\rho}{8 b}
\end{equation}
satisfies \(M r \le 1\) (lying inside the calibrated infrared regime) and \(E + 2 b r < (1 + \delta) E\). Notice that \(c_*\) depends only on \(\rho\) and \(b\), not on \(E, \delta, d\). For any limiting relative momentum representative \(x \in \R^2\) with \(\norm{x}_\infty \le c_* E\), the step target \(z = x / (m + 1)\) satisfies \(\norm{z}_\infty \le \rho r\).

Because \(\ell(q_i) \to \infty\), the effective transverse length \(\mathcal{B}_i = V_i / (1 + \max_w \norm{d_i(w)}_\infty)\) diverges even for arbitrarily elongated tori, so every ball of fixed positive radius \(\tau > 0\) in reciprocal space contains \(\Omega(\tau^2 V_i)\) discrete characters of \(\Ghat_i\). Fix \(\tau \le \min(1, \tau_0 / 2)\) (where \(\tau_0 > 0\) is the screening continuity radius) small enough that every discrete mode \(p\) inside the corresponding \(\tau\)-neighborhood of one of the three screened momenta~\eqref{eq:three-momenta} inherits a uniform boost from the joint screen \(Y_i\):
\begin{equation}\label{eq:screen-boost}
  \frac{d_*}{4}\norm{Y_i v}^2 \le \norm{Y_i A_{p, r} v}^2 + o(1)\norm{v}^2,
\end{equation}
connecting the three-point screening directly to free momentum selection across each neighborhood. We decompose the exact target character \(k - k_i \in \Ghat_i\) into \(m + 1\) discrete increments \(q_0 + q_1 + \dots + q_m = k - k_i\), each within \(\tau\) of \(z\) (taking approximations for the first \(m\) increments and the exact remainder for the last). For each increment \(q_j\), we pair a freely varying discrete momentum \(p_j\) within \(\tau\) of \(y = \gamma r e_1\) with its companion \(q_j - p_j\) within \(2\tau\) of \(z - y\); every pair shifts total momentum by exactly \(q_j\) while raising energy inside \([2 a r, 2 b r]\).

Now project \(\Omega_i\) onto \(\mathcal{L}_{K_i}([0, E/2])\), discarding norm squared at most \(2 \ip{\Omega_i}{K_i \Omega_i}/E \to 0\). Applying the \(m + 1\) momentum-matched pairs leaves the energy below
\[
  \frac{E}{2} + (m + 1)(2 b r) = \frac{3 E}{4} \le E.
\]
From that point onward, we apply zero-total-momentum pairs (pairing a momentum near \(y\) with its opposite near \(-y\)) and project onto \(\mathcal{L}_{K_i}((-\infty, E])\) at each step until the energy crosses \(E\). Because every pair transfers energy in \([2 a r, 2 b r]\) and \(E + 2 b r < (1 + \delta) E\) while \(E > (1 - \delta) E\), the component rejected at the first crossing of \(E\) lies strictly inside the open shell \(((1 - \delta) E, (1 + \delta) E)\) and has exact momentum \(k\).

To convert the positive screened weight into a dimension lower bound, track the family of vectors generated by all \((\Omega(V_i))^{m + 1}\) choices of the free pair momenta. By Parseval's identity and the commutator row bound for the filtered creation operators, the adjoint action satisfies a uniform Bessel bound on \(\mathcal{L}_{K_i}((-\infty, (1+\delta)E])\) (compare Buchholz's commutator estimate~\cite[Lemma~2.2]{Buchholz1990} and its lattice formulation~\cite[Theorem~3.11]{Bachmann2016}). Inducting backward through the zero-momentum crossing steps and the \(m + 1\) free pair layers shows that if the open-shell dimension at momentum \(k\) were at most \(V_i^m\), the retained squared norm would be bounded above by a constant (depending on \(E, \delta, m, \tau\)) times
\begin{equation}\label{eq:shell-contradiction}
  \text{commutation error} + \frac{V_i^m}{(\Omega(V_i))^{m + 1}} + \frac{\ip{\Omega_i}{K_i \Omega_i}}{E}
  \longrightarrow 0,
\end{equation}
contradicting the strictly positive joint weight \(b_0 > 0\) from Section~\ref{subsec:screening}. Thus \(\dim(\mathcal{L}_{K_i}(((1-\delta)E, (1+\delta)E)) \cap \calH^{(k)}) \ge V_i^m \ge V_i^d\) along every convergent sequence of relative momentum representatives with \(\norm{u}_\infty \le c_* E\). Finally, compactness of the closed ball \(\norm{u}_\infty \le c_* E\) upgrades this statement via a cofinal ultrafilter of putative counterexamples to a single simultaneous volume threshold valid for all allowed characters \(k\) in the cone at once, proving Theorem~\ref{thm:torus-shell} and Theorem~\ref{thm:main-shells}(2).

\section{Single-Sector Extensive Counting from One Plane Minimizer}\label{sec:extensive}

Section~\ref{sec:shells} required a sequence of finite-volume reference states converging locally to a metallic state. In this section we remove that convergence assumption completely and prove Theorem~\ref{thm:main-extensive}: the existence of a single translation-invariant energy-density minimizer \(\omega\) on \(\Z^2\) satisfying~\eqref{eq:ir-linear} already forces an extensive logarithmic state count \(\ge c V u^{3/4}\) inside a single integer charge sector on \emph{every} bounded-shape torus, regardless of which phase finite-volume periodic ground states select.

\subsection{Hilbert realization and local stability of a density minimizer}\label{subsec:stability}

Let \(\omega\) be any translation-invariant algebraic state on \(\Z^2\) minimizing \(\RePart \omega_{\mathrm{inc}_S}(h)\). The equivalence between translation-invariant energy-density minimization and the algebraic ground-state condition is classical~\cite[Theorem~2]{Bratteli1978}; see also~\cite{Bratteli1997} for the operator-algebraic setting. Here we construct a global Hilbert-space representation and derive the exact local ground-state inequality directly for the present finite-placement formulation using normalized two-Kraus operations.

Embed every finite-placement observable \(Y \in \mathcal{B}(\calH_I)\) into the bounded product algebra over all finite subsets \(\Lambda \subset \Z^2\) by applying the canonical extension \(\iota\) whenever \(f(I) \subseteq \Lambda\) and setting the entry to zero otherwise. Taking a positive ultralimit along the directed inclusion filter of finite subsets produces a positive state on the product algebra whose algebraic defects vanish on the tail; passing to the GNS quotient and completion yields a Hilbert space \(\mathcal{F}\), a unit vector \(\Omega \in \mathcal{F}\), and consistent unital \(*\)-representations \(\pi_f : \mathcal{B}(\calH_I) \to \mathcal{B}(\mathcal{F})\) recovering \(\ip{\Omega}{\pi_f(Y)\Omega} = \omega_f(Y)\) for every finite placement \(f : I \hookrightarrow \Z^2\).

Next, fix a finite placement \(f : I \hookrightarrow \Z^2\) and let \(D_{\mathrm{loc}}(f) = \sum_{x : (x + S) \cap f(I) \ne \emptyset} \pi(h_x)\) be the finite sum of \emph{all} translated interaction terms meeting \(f(I)\), including every bond crossing the boundary of \(f(I)\). Given any two-Kraus normalized local quantum operation \((K_1, K_2)\) on \(\mathcal{B}(\calH_I)\) satisfying \(K_1^\dagger K_1 + K_2^\dagger K_2 = \Id\), repeat the operation simultaneously on all translates of a sufficiently sparse square sublattice \((p \Z)^2\) so that no translated cluster \(x + S\) intersects more than one operated copy, and average over the \(p^2\) sublattice shifts. The resulting functional is again a translation-invariant algebraic state on \(\Z^2\), so energy-density minimality~\eqref{eq:minimizer} reduces to the finite variational inequality
\begin{equation}\label{eq:kraus-var}
  \RePart \ip{\Omega}{D_{\mathrm{loc}}(f) \Omega}
  \le \RePart \ip{\Omega}{\bigl(\pi_f(K_1)^\dagger D_{\mathrm{loc}}(f) \pi_f(K_1) + \pi_f(K_2)^\dagger D_{\mathrm{loc}}(f) \pi_f(K_2)\bigr)\Omega}.
\end{equation}

\begin{lemma}[Cayley-step local ground-state inequality]\label{lem:local-ground}
For every translation-invariant energy-density minimizer \(\omega\), every finite placement \(f : I \hookrightarrow \Z^2\), and every \(X \in \mathcal{B}(\calH_I)\),
\begin{equation}\label{eq:local-ground}
  \ImPart \ip{\pi_f(X)\Omega}{[D_{\mathrm{loc}}(f), \pi_f(X)]\Omega} = 0,
  \qquad
  \RePart \ip{\pi_f(X)\Omega}{[D_{\mathrm{loc}}(f), \pi_f(X)]\Omega} \ge 0.
\end{equation}
\end{lemma}

\begin{proof}
For any \(X \in \mathcal{B}(\calH_I)\) and small real \(t > 0\), the operator \(W_t = (\Id + t^2 X^\dagger X)^{-1}\) exists and the Cayley-step Kraus operators
\[
  K_1(t) = (\Id - t^2 X^\dagger X) W_t,
  \qquad
  K_2(t) = 2 t X W_t
\]
obey \(K_1(t)^\dagger K_1(t) + K_2(t)^\dagger K_2(t) = \Id\) identically, even when \(X\) is not normal. Direct expansion gives
\[
  K_1(t)^\dagger H K_1(t) + K_2(t)^\dagger H K_2(t) - H
  = 2 t^2 W_t^\dagger \bigl(2 X^\dagger H X - X^\dagger X H - H X^\dagger X\bigr) W_t.
\]
Substituting into~\eqref{eq:kraus-var}, dividing by \(2 t^2 > 0\), and sending \(t \downarrow 0\) (so \(W_t \to \Id\)) gives
\[
  0 \le \RePart \ip{\Omega}{\bigl(2 \pi_f(X)^\dagger D_{\mathrm{loc}}(f) \pi_f(X) - \pi_f(X^\dagger X) D_{\mathrm{loc}}(f) - D_{\mathrm{loc}}(f) \pi_f(X^\dagger X)\bigr)\Omega}.
\]
Applying the same inequality to \(Z_s = X^\dagger X + \ii s \Id\) for arbitrary \(s \in \R\) produces a linear term \(-4 s \ImPart \ip{\Omega}{\pi_f(X^\dagger X) D_{\mathrm{loc}}(f)\Omega}\), which can remain nonnegative for all \(s \in \R\) only if \(\ImPart \ip{\Omega}{\pi_f(X^\dagger X) D_{\mathrm{loc}}(f)\Omega} = 0\). Together with Hermiticity of \(\pi_f(X)^\dagger D_{\mathrm{loc}}(f) \pi_f(X)\), this yields~\eqref{eq:local-ground}.
\end{proof}

By polarization on the finite-dimensional cyclic subspace \(\{\pi_f(X)\Omega : X \in \mathcal{B}(\calH_I)\}\), Lemma~\ref{lem:local-ground} defines a finite-dimensional self-adjoint positive semidefinite local generator \(K_{\mathrm{aux}} \ge 0\) annihilating \(\Omega\) while preserving all crossing interaction terms of the infinite plane.

\subsection{Resolvent-saturated packets and target reset}\label{subsec:reset}

To transfer the infrared optical signal of \(\omega\) onto an arbitrary fixed target torus \(X\) of shape bound \(D\) without touching any periodic ground state of \(X\), we separate two spatial scales: hold \(X\) (of linear size \(L\)) fixed while taking a sequence of much larger auxiliary regions of side \(L_{\mathrm{aux}} \to \infty\) cut from \(\omega\).

On each auxiliary region, let \(J_{\mathrm{geom}} > 0\) denote the microscopic geometry bound (absorbing the interaction range, norms, and shape bound \(D\)), and apply the Peierls electric field only inside an interior core square of linear size asymptotic to \(2 L_{\mathrm{aux}} / (100 J_{\mathrm{geom}})\) (leaving the ambient positive generator \(K_{\mathrm{aux}}\) uncut). As \(L_{\mathrm{aux}} \to \infty\) at fixed local cutoff \(R\), rim sites have vanishing area density, so the masked response converges to a fixed positive area fraction \((2 / (100 J_{\mathrm{geom}}))^2\) times \(F_{\nu, R}(v)\). Thus the auxiliary region inherits the two-sided infrared linear optical bounds~\eqref{eq:ir-linear}, and therefore the positive transfer band \([a r, b r]\) of Section~\ref{subsec:continuation}.

To build uniformly bounded raising operators with controllable commutators across the whole bulk, form the Lipschitz tent \(f_r(x) = \max(1 - 16 r \norm{d(x)}_\infty, 0)\), its scaled discrete autocorrelation envelope \(e_r(x) = r^2 \sum_y f_r(y) f_r(x - y)\), and the stencil-interpolated charge density \(\widetilde{n}_y = \sum_{a, m} w_{a, m} n_{y - z_m, a}\) using the barycentric weights~\eqref{eq:stencil}. Translating \(e_r\) defines localized Hermitian charge packets \(Q_{x, r} = \sum_y e_r(y - x) \widetilde{n}_y\). Using the compact-time filter \(j(z) = z \eta(z)^2\), set
\begin{equation}\label{eq:saturated-packets}
  X_x = \alpha \sqrt{r}\, j(\ad_{K_{\mathrm{aux}}}/r) Q_{x, r},
  \qquad
  B_x = (\Id - X_x)^{-1} - \Id,
  \qquad
  A_x = g(\ad_{K_{\mathrm{aux}}}/r) B_x,
\end{equation}
where \(g\) is the smooth filter supported in \([a, b] \subset (0, \infty)\) and \(\alpha \in (0, 1]\) is a small constant independent of \(r\). Because \(j(-z) = -\overline{j(z)}\) and \(Q_{x, r}\) is Hermitian, \(X_x\) is skew-adjoint (\(X_x^\dagger = -X_x\)), so the resolvent \((\Id - X_x)^{-1}\) automatically exists with \(\norm{\Id + B_x} \le 1\) and \(\norm{B_x} \le 2\), and obeys the exact commutator contraction
\[
  \bigl\|[B_x, B_y^\dagger]\bigr\| \le \bigl\|[X_x, X_y^\dagger]\bigr\|.
\]
Choosing \(\alpha \in (0, 1]\) small enough using both the unfiltered intensity bound on \(X_x\) and the uniform operator-norm bound \(\sqrt{r}\norm{g(K_{\mathrm{aux}}/r) j(\ad_{K_{\mathrm{aux}}}/r) Q_{x, r}} \le D\) absorbs the quadratic saturation error \(B_x - X_x = X_x B_x\) into half the leading signal. Consequently, for every fixed \(r \in (0, r_0]\) and every fixed \(R \ge 1/r\), all sufficiently large auxiliary regions obey \(\sum_{x \in \mathrm{core}(R)} \norm{A_x \Omega}^2 \ge d_0 V_{\mathrm{aux}} r\), while finite-speed propagation and autocorrelation decay yield the uniform commutator row bound
\begin{equation}\label{eq:row-bound}
  \sup_x \sum_y \bigl\|[A_x, A_y^\dagger]\bigr\| \le \frac{R_0}{r^2}.
\end{equation}

Now fix a tile control constant \(J \ge 1000 J_{\mathrm{geom}}\) governing the boundary seam and overlap bounds, and embed the fixed target torus \(X\) (using its Euclidean-nearest fundamental domain) at translated anchors inside the auxiliary region. Averaging over anchors selects one placement \(x\) whose target center set satisfies
\[
  \sum_{z \in \mathrm{centers}} \norm{A_{x + f(z)} \Omega}^2 \ge \frac{V}{J^3}\, d_0 r.
\]
Write \(\phi : \mathcal{B}(\calH_G) \to \mathcal{B}(\calH_{\mathrm{aux}})\) for the unital \(*\)-embedding of the target algebra, and decompose the ambient positive generator as
\begin{equation}\label{eq:ambient-split}
  K_{\mathrm{aux}} = \phi(K) + Z + W,
\end{equation}
where \(K = H - E_0 \Id\) is the shifted target Hamiltonian, \(Z\) commutes with \(\phi(\mathcal{B}(\calH_G))\) (the exterior terms), and the seam operator \(W = \sum_j W_j\) sums the bonds cut or added along the target boundary, with \(\sum_j \norm{W_j} \le J L\), bounded overlap for each \(W_j\), and commutation of each \(W_j\) with all target local terms and charge densities within radius \(3 L / J\) of the origin (needed for finite-speed seed transfer).

\begin{lemma}[Ground-state reset comparison]\label{lem:reset}
Under~\eqref{eq:ambient-split} with \(K_{\mathrm{aux}} \ge 0\), \(K\) self-adjoint admitting a unit vector \(v \in \ker K\), \([Z, \phi(\mathcal{B}(\calH_G))] = 0\), and \(\norm{W} \le J L\), every vector \(\psi \in \calH_{\mathrm{aux}}\) satisfies
\begin{equation}\label{eq:reset-bound}
  \ip{\psi}{\phi(K)\psi} \le \ip{\psi}{K_{\mathrm{aux}}\psi} + 2 J L \norm{\psi}^2.
\end{equation}
\end{lemma}

\begin{proof}
Pick a normalized target ground vector \(v \in \calH_G\) (\(K v = 0\)) and an orthonormal eigenbasis \(\{e_i\}\) of \(K\). The rank-one matrix units \(R_i = \ket{v}\bra{e_i} \in \mathcal{B}(\calH_G)\) satisfy \(\sum_i R_i^\dagger R_i = \Id\) and \(K R_i = 0\). Because \(Z\) commutes with \(\phi(R_i)\), applying \(K_{\mathrm{aux}} \ge 0\) to each reset vector \(\phi(R_i)\psi\) and taking real parts gives
\begin{align*}
  0 \le \ip{\phi(R_i)\psi}{K_{\mathrm{aux}} \phi(R_i)\psi}
  &= \RePart \ip{\phi(R_i)\psi}{Z \phi(R_i)\psi} + \RePart \ip{\phi(R_i)\psi}{W \phi(R_i)\psi} \\
  &\le \RePart \ip{\phi(R_i)\psi}{Z \phi(R_i)\psi} + J L \norm{\phi(R_i)\psi}^2.
\end{align*}
Summing over \(i\) uses \(\sum_i \phi(R_i)^\dagger \phi(R_i) = \Id\) to yield \(\RePart \ip{\psi}{Z\psi} \ge -J L \norm{\psi}^2\). Combining this with \(\RePart \ip{\psi}{W\psi} \ge -J L \norm{\psi}^2\) in~\eqref{eq:ambient-split} gives~\eqref{eq:reset-bound}.
\end{proof}

Set \(P = \chi(K / L)\), where \(\chi\) is a smooth cutoff with \(\chi = 1\) on \([0, 3 J]\) and \(\chi = 0\) above \(4 J\) (so \(\norm{P} \le 1\), \([Q, P] = 0\), and \(\ran P \subseteq \mathcal{L}_K([0, 4 J L])\)). By Lemma~\ref{lem:reset} and finite-speed localization across the seam, whenever \(L r^4 \ge B_{\mathrm{seed}}\) (for a model-dependent deposit threshold \(B_{\mathrm{seed}} > 0\)), the lifted operator \(\sum_x \phi(A_x^{\mathrm{tgt}} P)^\dagger \phi(A_x^{\mathrm{tgt}} P)\) retains expectation at least \(S_0 V r\) in \(\Omega\). Because the positive sum-of-squares operator \(\sum_x (A_x^{\mathrm{tgt}} P)^\dagger (A_x^{\mathrm{tgt}} P)\) commutes with \(Q\) while \(\ee^{2\pi\ii Q} = \Id\) forces all eigenvalues of \(Q\) to be integers, selecting a common eigenvector \(y\) of this positive operator and \(Q\) (with eigenvalue \(q \in \Z\)) and setting \(\psi = P y \ne 0\) extracts a seed vector in one exact integer charge sector \(q \in \Z\) obeying
\begin{equation}\label{eq:seed-props}
\begin{gathered}
  \psi \in \mathcal{L}_K\bigl([0, 4 J L]\bigr) \cap \ker(Q - q\Id), \\
  \sum_x \norm{A_x^{\mathrm{tgt}} \psi}^2 \ge S_0 V r \norm{\psi}^2,
  \qquad
  \sup_x \sum_y \bigl\|[A_x^{\mathrm{tgt}}, (A_y^{\mathrm{tgt}})^\dagger]\bigr\| \le \frac{R_0}{r^2},
\end{gathered}
\end{equation}
where each \(A_x^{\mathrm{tgt}}\) commutes with \(Q\) and shifts energy in \([a r, b r]\). Note that \(\psi\) sits below \(4 J L\) rather than at the periodic ground energy \(E_0\), which is precisely why boundary-scale energy mismatches between the plane minimizer and the periodic torus cause no obstruction.

\subsection{Forward--descent packing and single-momentum splitting}\label{subsec:packing}

Starting from the single-sector seed \(\psi\) in~\eqref{eq:seed-props}, write \(R' = R_0 / r^2\). We count length-\(m\) ordered products \(A_{x_m}^{\mathrm{tgt}} \cdots A_{x_1}^{\mathrm{tgt}} \psi\) without assuming orthogonality or statistical independence of the excitations, combining a forward commutator recurrence with a Buchholz-type descent bound~\cite{Buchholz1990,Bachmann2016} controlled by the same commutator row bound~\eqref{eq:row-bound}.

\begin{lemma}[Forward--descent packing]\label{lem:packing}
Let \(K \ge 0\), let \(W \subset \calH\) be a subspace invariant under operators \(\{A_x\}_{x \in \Lambda}\) that shift \(K\)-energy into \([a', b']\) (\(0 \le a' \le b'\)) and obey \(\sup_x \sum_y \norm{[A_x, A_y^\dagger]} \le R'\) (\(R' > 0\)). Suppose \(\psi \in \mathcal{L}_K([e, f]) \cap W\) is nonzero and integers \(0 \le m \le n\) with \(n > 0\) satisfy
\begin{equation}\label{eq:packing-cond}
  f + m b' < n a',
  \qquad
  4 n R' \norm{\psi}^2 \le \sum_{x \in \Lambda} \norm{A_x \psi}^2.
\end{equation}
Then \(\dim(\mathcal{L}_K([e + m a',\, f + m b']) \cap W) \ge 2^m\).
\end{lemma}

\begin{proof}
Define the forward total squared norm \(M_m(\psi) = \sum_{x_1, \dots, x_m} \norm{A_{x_m} \cdots A_{x_1} \psi}^2\). Commuting \(A_x^\dagger\) past \(A_y\) inductively gives \(M_{j+1}(\psi) \ge (\sum_x \norm{A_x \psi}^2 / \norm{\psi}^2 - j R') M_j(\psi)\); for \(j < m \le n\) and the second condition in~\eqref{eq:packing-cond}, the prefactor is at least \(2 n R'\), so \(M_m(\psi) \ge (2 n R')^m \norm{\psi}^2\).

In the opposite direction, let \(\phi\) be any unit vector in \(\mathcal{L}_K((-\infty, f + m b'])\). Because each \(A_x^\dagger\) lowers energy by at least \(a'\) and \(f + m b' - n a' < 0\) while \(K \ge 0\), every \(n\)-fold adjoint product \(A_{x_n}^\dagger \cdots A_{x_1}^\dagger \phi\) vanishes identically. Applying the same commutator recurrence backward from vanishing \(n\)-fold load yields \(\sum_{x_1, \dots, x_m} \norm{A_{x_1}^\dagger \cdots A_{x_m}^\dagger \phi}^2 \le (n R')^m \norm{\phi}^2\). Summing the Cauchy--Schwarz overlaps \(\abs{\ip{\phi_j}{A_{x_m} \cdots A_{x_1} \psi}}^2 = \abs{\ip{A_{x_1}^\dagger \cdots A_{x_m}^\dagger \phi_j}{\psi}}^2\) over an orthonormal basis \(\{\phi_j\}\) of \(U = \mathcal{L}_K([e + m a',\, f + m b']) \cap W\) gives
\[
  (2 n R')^m \norm{\psi}^2
  \le M_m(\psi)
  = \sum_{j = 1}^{\dim U} \sum_{x_1, \dots, x_m} \abs{\ip{\phi_j}{A_{x_m} \cdots A_{x_1} \psi}}^2
  \le (\dim U)\, (n R')^m \norm{\psi}^2.
\]
Canceling \((n R')^m \norm{\psi}^2 > 0\) yields \(\dim U \ge 2^m\).
\end{proof}

Apply Lemma~\ref{lem:packing} to~\eqref{eq:seed-props} with \(e = 0\), \(f = 4 J L\), \(a' = a r\), \(b' = b r\), and \(W = \ker(Q - q\Id)\). Fix an integer \(k > 2 b / a\), set \(\kappa = S_0 / (4 k R_0)\), and define
\begin{equation}\label{eq:m-n-choice}
  m = \lfloor \kappa V r^3 \rfloor,
  \qquad
  n = k m,
  \qquad
  B_0 = \max\!\biggl(\frac{2}{\kappa},\, \frac{8 J}{\kappa b}\biggr),
  \qquad
  A_* = \max(B_0, B_{\mathrm{seed}}).
\end{equation}
Whenever \(r \in (0, r_0]\) and \(L r^4 \ge A_*\), the seed extraction holds and we have \(\kappa V r^3 \ge 2\), hence \(m \ge \half \kappa V r^3 > 0\), \(4 J L \le m b r\), \(4 J L + m b r \le 2 m b r < k m a r = n a r\), and \(4 n R' = 4 k m R_0 / r^2 \le S_0 V r\). Thus Lemma~\ref{lem:packing} yields
\begin{equation}\label{eq:r-window}
  \dim\Bigl(\mathcal{L}_K\bigl([\tfrac{1}{2}\kappa a V r^4,\; 2 \kappa b V r^4]\bigr) \cap \ker(Q - q\Id)\Bigr)
  \ge 2^m \ge \exp\bigl(\tfrac{1}{2}\kappa (\log 2) V r^3\bigr).
\end{equation}
Rescaling \(u = 2 \kappa b r^4\) sets the upper endpoint to \(u V\) with strictly positive lower endpoint factor \(a_{\mathrm{win}} = a / (4 b) \in (0, 1)\), exponent \(c V u^{3/4}\), and final finite-size thresholds
\[
  B = \max\bigl(2 \kappa b A_*,\, 64 J_{\mathrm{geom}}^2\bigr),
  \qquad
  u_0 = \min\bigl(2 \kappa b r_0^4,\, 1\bigr),
\]
where \(J_{\mathrm{geom}}\) is the microscopic geometry bound ensuring torus regularity for all \(u \in (0, u_0]\) with \(L u \ge B\), proving~\eqref{eq:main-extensive}. Finally, writing \(r = u^{1/4}\) anew, because translations \(U_z\) commute with both \(K\) and \(Q\), the band \(\mathcal{L}_K([a_{\mathrm{win}} r^4 V, r^4 V]) \cap \ker(Q - q\Id)\) decomposes orthogonally across the \(V\) characters \(k \in \Ghat\); averaging over \(k\) selects one character \(k \in \Ghat\) whose joint dimension is at least \(V^{-1} \exp(c V r^3) = \exp(c V r^3 - \log V)\), proving~\eqref{eq:main-window} and completing Theorem~\ref{thm:main-extensive}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.28,0.90) rectangle (7.58,5.40);
  \fill[white] (1.28,0.90) rectangle (7.58,5.40);

  \fill[prlbluefill]
    (2.544,4.229) -- (7.580,4.229) -- (7.580,2.071) -- cycle;

  \draw[prlblue,densely dashed,line width=0.95pt] (2.544,4.229) -- (7.580,4.229);
  \draw[prlblue,line width=1.25pt] (2.544,4.229) -- (7.580,2.071);
  \fill[prlblue] (2.544,4.229) circle (1.7pt);

  \draw[prlverm,dash dot,line width=1.0pt] (1.280,4.500) -- (5.480,0.900);

  \draw[prlpurple,line width=0.95pt,->] (4.848,3.242) -- (7.320,3.242);
  \fill[prlpurple] (4.848,3.242) circle (1.7pt);
  \node[anchor=south,font=\scriptsize,text=prlpurple] at (6.12,3.30)
    {Fixed \(u\): \(L \to \infty\)};

  \node[anchor=center,font=\scriptsize,text=prlblue] at (5.72,3.96)
    {\(\log d_q \ge c V u^{3/4}\)};
  \node[anchor=west,font=\scriptsize,text=prlslate] at (1.42,2.10)
    {Outside \(L u \ge B\)};

  \draw[prlblue,line width=1.15pt] (1.50,1.72) -- (1.92,1.72);
  \node[anchor=west,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=prlblue,inner sep=0pt]
    at (2.00,1.72) {\(u = B / L\)};
  \draw[prlblue,densely dashed,line width=0.95pt] (1.50,1.42) -- (1.92,1.42);
  \node[anchor=west,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=prlblue,inner sep=0pt]
    at (2.00,1.42) {\(u = u_0\)};
  \draw[prlverm,dash dot,line width=1.0pt] (1.50,1.12) -- (1.92,1.12);
  \node[anchor=west,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=prlverm,inner sep=0pt]
    at (2.00,1.12) {Fixed \(E\): \(u \propto L^{-2}\)};
\end{scope}

\draw[black,line width=0.7pt] (1.28,0.90) rectangle (7.58,5.40);
\foreach \tx/\tl in {1.28/1, 3.38/2, 5.48/3, 7.58/4} {
  \draw[black,line width=0.55pt] (\tx,0.90) -- (\tx,1.03);
  \draw[black,line width=0.55pt] (\tx,5.40) -- (\tx,5.27);
  \node[below=2pt,font=\scriptsize] at (\tx,0.90) {\(10^{\tl}\)};
}
\foreach \tx in {2.33,4.43,6.53} {
  \draw[black,line width=0.4pt] (\tx,0.90) -- (\tx,0.98);
  \draw[black,line width=0.4pt] (\tx,5.40) -- (\tx,5.32);
}
\foreach \ty/\tl in {0.90/-5, 1.80/-4, 2.70/-3, 3.60/-2, 4.50/-1, 5.40/0} {
  \draw[black,line width=0.55pt] (1.28,\ty) -- (1.41,\ty);
  \draw[black,line width=0.55pt] (7.58,\ty) -- (7.45,\ty);
  \node[left=2pt,font=\scriptsize] at (1.28,\ty) {\(10^{\tl}\)};
}
\foreach \ty in {1.35,2.25,3.15,4.05,4.95} {
  \draw[black,line width=0.4pt] (1.28,\ty) -- (1.36,\ty);
  \draw[black,line width=0.4pt] (7.58,\ty) -- (7.50,\ty);
}
\node[anchor=north west,font=\footnotesize\bfseries,inner sep=3.5pt] at (1.34,5.36) {(a)};
\node[font=\footnotesize] at (4.43,0.28) {Linear torus scale \(L = \sqrt{V}\)};
\node[rotate=90,font=\footnotesize] at (0.20,3.15) {Energy density \(u = E/V\)};

\node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (8.10,5.40) {(b)};

\begin{scope}[shift={(8.72,0.90)}]
  \draw[black,->,line width=0.65pt] (0.20,0.40) -- (5.55,0.40);
  \draw[black,->,line width=0.65pt] (0.20,0.40) -- (0.20,4.38);
  \node[font=\footnotesize] at (2.88,-0.62) {Temperature \(T\)};
  \node[left=2pt,font=\scriptsize] at (0.20,4.05) {\(P\)};

  \draw[prlslate!60,densely dotted,line width=0.6pt] (0.20,1.05) -- (5.35,1.05);
  \node[left=2pt,font=\scriptsize] at (0.20,1.05) {\(P(0)\)};

  \draw[prlverm,densely dashed,line width=1.05pt]
    plot[domain=0:3.95,samples=40] ({0.20+\x},{1.05+0.0034*\x*\x*\x*\x});

  \draw[prlblue,line width=1.3pt]
    plot[domain=0:4.02,samples=40] ({0.20+\x},{1.05+0.0090*\x*\x*\x*\x+0.055*\x*\x});

  \draw[prlpurple,line width=0.95pt] (2.1427,1.05) -- (4.15,3.3521);

  \draw[prlslate,densely dotted,line width=0.85pt] (0.20,1.05) -- (3.05,2.0905);

  \draw[prlslate!55,densely dotted,line width=0.55pt] (3.05,0.40) -- (3.05,2.0905);
  \node[below=2pt,font=\scriptsize] at (3.05,0.40) {\(T\)};
  \draw[prlslate!55,densely dotted,line width=0.55pt] (4.15,0.40) -- (4.15,4.0991);
  \node[below=2pt,font=\scriptsize] at (4.15,0.40) {\(T_0'\)};

  \fill[prlblue] (0.20,1.05) circle (1.8pt);
  \fill[prlpurple] (3.05,2.0905) circle (2.0pt);

  \node[anchor=east,font=\scriptsize,text=prlblue] at (3.35,3.78) {\(P(T)\) (convex)};
  \node[anchor=west,font=\scriptsize,text=prlpurple,align=left] at (4.22,3.26)
    {Slope \(\in [P'_-,P'_+]\)\\[-1pt]\(\ge (P(T)-P(0))/T\)};
  \node[anchor=west,font=\scriptsize,text=prlverm] at (4.22,1.88) {\(P(0) + c' T^4\)};
  \node[anchor=south east,font=\fontsize{6.4pt}{7.4pt}\selectfont,text=prlslate] at (2.10,1.72)
    {secant \(\ge c' T^3\)};
\end{scope}
\end{tikzpicture}
\caption{Extensive admissibility domain and thermodynamic pressure convexity.
\textbf{(a)}~Log-log \((L, u)\) admissibility region for Theorem~\ref{thm:main-extensive} (\(u = E / V\); illustrative parameters \(u_0 = 0.05\), \(B = 2.0\), not certified constants). The certified single-sector window \(u \in [B/L, u_0]\) (pale blue) lies between the upper cutoff \(u = u_0\) (dashed blue) and the boundary-cost threshold \(u = B/L\) (solid blue); fixing any \(u \in (0, u_0]\) and sending \(L \to \infty\) (plum arrow) enters the certified region eventually and yields \(\liminf \sigma_{X_i}(u) \ge c u^{3/4}\) (Theorem~\ref{thm:main-pressure}(3)), whereas fixed total energy \(u \propto L^{-2}\) (vermilion dash-dotted line) exits the extensive region (white exterior).
\textbf{(b)}~Schematic convexity of the thermodynamic pressure \(P(T)\) (solid blue) above the quartic lower envelope \(P(0) + c' T^4\) (dashed vermilion) on the guaranteed range \(T \in (0, T_0']\) (illustrative curves, not certified constants). Because the finite-volume Boltzmann supporting line lies below \(P_X(S)\) down to \(S = 0\), finite volumes obey \(s_X(T) \ge (P_X(T) - P_X(0))/T\), while in the thermodynamic limit every supporting slope (illustrated by the solid plum line) and \(\liminf_i s_{X_i}(T)\) dominate the secant \((P(T) - P(0))/T \ge c' T^3\) (dotted slate).}
\label{fig:extensive-pressure}
\end{figure}

\section{Thermodynamic Pressure and Low-Temperature Entropy Bounds}\label{sec:pressure}

We now prove Theorem~\ref{thm:main-pressure}, treating the unconditional thermodynamic limit and zero-temperature variational identity first and then combining Theorem~\ref{thm:main-extensive} with finite-volume convexity to deduce the quartic pressure increment and cubic entropy bounds.

\subsection{Unconditional existence of a common thermodynamic pressure}\label{subsec:pressure-limit}

Fix a microscopic model \(A\) with finite nonempty on-site basis \(\sigma\). No optical hypothesis enters this subsection or Section~\ref{subsec:variational}. Recall the unshifted grand-canonical pressure \(P_X(T)\) in~\eqref{eq:thermo-defs}, with any fixed chemical potential absorbed into the local term \(h\). For the general thermodynamic-limit and convexity framework on lattice systems, see~\cite{Ruelle1969,Israel1979}.

To establish convergence along arbitrary bounded-shape growing sequences (including tilted tori), we pack a large Euclidean-nearest fundamental domain of side parameter \(L'\) with disjoint translated copies of a smaller nearest fundamental domain of side parameter \(L\). Every copy embeds as an exact disjoint tensor factor on \(\calH_{G'}\). Along the boundary of each copy, the sites whose translated cluster \(x + S\) crosses the domain seam contribute at most \(1288 J^2 L\) difference terms, while the uncovered sites around the boundary of the large torus number at most \(206080 J^2 L L'\). Grouping the Hamiltonian \(H'\) of the large torus as the sum of \(n\) disjoint copies of \(H\) plus the seam and uncovered terms \(R_{\mathrm{err}}\) gives
\begin{equation}\label{eq:tiling-bound}
  \norm{R_{\mathrm{err}}} \le C_0\bigl(n L + L L'\bigr)
\end{equation}
for a constant \(C_0\) depending only on \(A\) and the shape bound \(D\). Applying the Peierls--Bogoliubov inequality~\cite[Theorem~4.1]{Reible2022} at \(T > 0\), or direct variational comparison at \(T = 0\), across the \(n\) commuting tensor factors yields the one-sided comparison
\begin{equation}\label{eq:one-sided-P}
  P_X(T) \le P_{X'}(T) + O_T\!\biggl(\frac{1}{L} + \frac{L}{L'}\biggr),
\end{equation}
where the implicit constant depends only on \(A\), \(D\), and \(T\) (and includes the finite on-site entropy \(\log\abs{\sigma}\) on the omitted fraction \(O(L / L')\)). Taking \(\liminf_{L' \to \infty}\) at fixed \(L\) followed by \(\limsup_{L \to \infty}\) shows that \(\{P_{X_i}(T)\}\) converges for every growing sequence \(\{X_i\}\) of bounded shape \(D\) and every fixed \(T \ge 0\).

To prove that the limit \(P(T)\) is completely independent of the shape bound \(D\) and of the chosen sequence, interleave any two growing sequences \(\{X_i\}\) (shape bound \(D\)) and \(\{Y_i\}\) (shape bound \(D'\)) into the alternating sequence \(Z_{2 i} = X_i\), \(Z_{2 i + 1} = Y_i\). Because \(\{Z_i\}\) is growing of bounded shape \(\max(D, D')\), \(\{P_{Z_i}(T)\}\) converges, forcing \(\lim_i P_{X_i}(T) = \lim_i P_{Y_i}(T)\). This proves the first assertion of Theorem~\ref{thm:main-pressure}(1).

\subsection{Zero-temperature variational attainment}\label{subsec:variational}

We next identify \(-P(0)\) with the exact minimum energy density over all translation-invariant algebraic states on \(\Z^2\).

\begin{proposition}[Zero-temperature variational identity]\label{prop:var}
Let \(P : [0, \infty) \to \R\) be the common thermodynamic pressure of \(A\). Then the set \(\{\RePart \omega_{\mathrm{inc}_S}(h) : \omega \text{ invariant}\}\) has a minimum, and that minimum equals \(-P(0)\).
\end{proposition}

\begin{proof}
For the lower bound, let \(\omega\) be any translation-invariant algebraic state and let \(Y\) be any torus sample of \(A\) of bounded shape \(D\) and sufficiently large size \(L\). Restrict \(\omega\) to a Euclidean nearest fundamental domain embedding \(f : G \hookrightarrow \Z^2\). Because the spectral projections of \(H\) are positive and sum to \(\Id\), positivity and normalization of \(\omega_f\) give \(E_0 \le \RePart \omega_f(H)\). Every site \(i \in G\) whose cluster \(i + S\) stays inside the fundamental domain satisfies \(\omega_f(h_i) = \omega_{\mathrm{inc}_S}(h)\) by compatibility and translation invariance, whereas the remaining cut sites number at most \(1288 J^2 L\) and each has \(\abs{\RePart\omega_f(h_i) - \RePart\omega_{\mathrm{inc}_S}(h)} \le 2\norm{h}\). Dividing by \(V = L^2\) gives
\begin{equation}\label{eq:upper-trial}
  -P_Y(0) = \frac{E_0}{V} \le \RePart \omega_{\mathrm{inc}_S}(h) + \frac{1288 J^2 (2 \norm{h})}{L}.
\end{equation}
Sending \(L \to \infty\) along a growing sequence yields \(-P(0) \le \RePart \omega_{\mathrm{inc}_S}(h)\) for every invariant state \(\omega\).

For attainment, take a growing sequence \(\{X_i\}\) of bounded shape \(D\) and choose for each \(i\) a normalized periodic ground vector \(\psi_i \in \calH_{G_i}\) with \(H_i \psi_i = E_{0, i} \psi_i\). For every finite placement \(f : I \hookrightarrow \Z^2\), once \(\ell(q_i)\) is large enough that \(q_i \circ f\) is injective, define the translation-averaged expectation
\[
  \nu_i(f, Y) = \frac{1}{V_i} \sum_{x \in G_i} \ip{\psi_i}{\iota_{x + q_i \circ f}(Y)\psi_i},
\]
and pass to a common ultralimit \(\omega_*\) along an ultrafilter refining \(i \to \infty\). Normalization, linearity, positivity, inclusion consistency, and translation invariance pass directly to \(\omega_*\), and on the interaction cluster \(S\) we have \(\RePart \nu_i(\mathrm{inc}_S, h) = E_{0, i} / V_i = -P_{X_i}(0) \to -P(0)\). Thus \(\RePart (\omega_*)_{\mathrm{inc}_S}(h) = -P(0)\).
\end{proof}

Notice that Proposition~\ref{prop:var} is completely unconditional; in general, the attaining state \(\omega_*\) constructed from periodic ground states need not coincide with the optically metallic minimizer \(\omega\) assumed in Theorem~\ref{thm:main-extensive}.

\subsection{Quartic pressure increment and cubic entropy bounds}\label{subsec:T4-entropy}

Assume now that some translation-invariant energy-density minimizer \(\omega\) satisfies the infrared linear optical condition~\eqref{eq:ir-linear}.

First, fix a shape bound \(D > 0\). For any growing sequence \(\{X_i\}\) of bounded shape \(D\) and any fixed \(u \in (0, u_0]\), the threshold \(L_i u \ge B\) holds eventually as \(L_i \to \infty\). Because the single-sector window \(\mathcal{L}_{K_i}([a u V_i, u V_i]) \cap \ker(Q_i - q_i\Id)\) is contained in \(\mathcal{L}_{K_i}([0, u V_i])\), dividing~\eqref{eq:main-extensive} by \(V_i\) and taking \(\liminf_{i \to \infty}\) immediately gives the microcanonical entropy lower bound \(\liminf_{i \to \infty} \sigma_{X_i}(u) \ge c u^{3/4}\) in~\eqref{eq:main-entropies}.

Second, for any torus \(X\) with \(\ell(q) \ge L / D\) and any \(T > 0\), restricting the thermal trace \(\Tr \ee^{-K / T} = \ee^{E_0 / T} \Tr \ee^{-H / T}\) to the single-sector window of~\eqref{eq:main-window} (where \(K \le r^4 V\) and dimension is at least \(\exp(c V r^3)\)) gives
\[
  P_X(T) - P_X(0)
  = \frac{T}{V} \log \Tr \ee^{-K / T}
  \ge \frac{T}{V} \bigl(c V r^3 - \frac{r^4 V}{T}\bigr)
  = c T r^3 - r^4
\]
whenever \(r \in (0, r_0]\) and \(L r^4 \ge B\). Setting \(r = y T\) with \(y = c / 2\) yields
\begin{equation}\label{eq:finite-T4}
  P_X(T) - P_X(0) \ge \frac{c^4}{16}\, T^4
\end{equation}
for all \(T \in (0, r_0 / y]\) satisfying \(L T^4 \ge B / y^4\), proving the finite-volume pressure increment of Theorem~\ref{thm:main-pressure}(2). Picking a single reference sequence of square tori (with a fixed model-dependent shape bound) and sending \(L \to \infty\) at fixed \(T \in (0, T_0']\) yields \(P(T) - P(0) \ge c' T^4\) for the common thermodynamic pressure \(P(T)\), with constants \(c', T_0' > 0\) independent of \(D\).

Third, to extract convexity and lower bounds on both one-sided entropy slopes and the finite-volume Gibbs entropy density \emph{without} interchanging temperature differentiation with the thermodynamic limit, we use the exact finite-size Boltzmann supporting-line inequality (illustrated in Figure~\ref{fig:extensive-pressure}(b)).

\begin{lemma}[Finite-volume Boltzmann supporting line]\label{lem:boltzmann}
For every torus sample \(X\) of \(A\), every \(T > 0\), and every \(S \ge 0\) (including \(S = 0\)),
\begin{equation}\label{eq:boltzmann-line}
  P_X(T) + (S - T)\, s_X(T) \le P_X(S).
\end{equation}
\end{lemma}

\begin{proof}
For every eigenvalue \(E_j\) of \(H\) and \(T > 0\), \(P_X(T) V = -E_j - T \log p_j(T)\). When \(S = 0\), we have \(-E_j \le -E_0 = P_X(0) V\) for every \(j\); multiplying by \(p_j(T) > 0\), summing over \(j\) using \(\sum_j p_j(T) = 1\), and dividing by \(V\) gives \(P_X(T) - T s_X(T) \le P_X(0)\), which is~\eqref{eq:boltzmann-line} at \(S = 0\). When \(S > 0\), we have \(-E_j = P_X(S) V + S \log p_j(S)\) with \(p_j(S) > 0\); multiplying by \(p_j(T) > 0\) and applying the elementary inequality \(x(\log y - \log x) \le y - x\) (for \(x = p_j(T)\), \(y = p_j(S)\)) yields
\[
  p_j(T) P_X(T) V + (S - T)\bigl(-p_j(T)\log p_j(T)\bigr)
  \le p_j(T) P_X(S) V + S\bigl(p_j(S) - p_j(T)\bigr).
\]
Summing over all \(j\) uses \(\sum_j p_j(T) = \sum_j p_j(S) = 1\) and dividing by \(V\) yields~\eqref{eq:boltzmann-line}.
\end{proof}

By Lemma~\ref{lem:boltzmann}, the difference quotients of \(P_X\) on \([0, \infty)\) are nondecreasing (as \(s_X(T)\) separates left and right slopes at every \(T > 0\)), so each \(P_X\) is convex on \([0, \infty)\). Pointwise convergence \(P_{X_i}(T) \to P(T)\) preserves convexity of \(P\) on \([0, \infty)\). For any convex function \(P\) on \([0, \infty)\) and any \(T > 0\), both one-sided derivatives \(P'_-(T)\) and \(P'_+(T)\) exist and satisfy
\[
  \frac{P(T) - P(0)}{T} \le P'_-(T) \le P'_+(T).
\]
Combining this with the quartic pressure increment \(P(T) - P(0) \ge c' T^4\) proved above yields \(c' T^3 \le (P(T) - P(0))/T \le P'_-(T) \le P'_+(T)\) for all \(T \in (0, T_0']\). Finally, setting \(S = 0\) in~\eqref{eq:boltzmann-line} gives \(s_{X_i}(T) \ge (P_{X_i}(T) - P_{X_i}(0)) / T\) for every \(i\); taking \(\liminf_{i \to \infty}\) along any growing sequence of bounded shape \(D\) gives
\[
  \liminf_{i \to \infty} s_{X_i}(T) \ge \lim_{i \to \infty} \frac{P_{X_i}(T) - P_{X_i}(0)}{T} = \frac{P(T) - P(0)}{T} \ge c' T^3.
\]
This completes the proof of Theorem~\ref{thm:main-pressure}.

\section{Physical Consequences and Open Questions}\label{sec:discussion}

Our results connect two distinct strands of quantum many-body theory: topological momentum-counting constraints on periodic lattices and thermodynamic obstructions for zero-temperature dissipative bosonic phases.

\paragraph{Rank-free Lieb--Schultz--Mattis constraints beyond ground states.}
Earlier higher-dimensional LSM results include adiabatic flux-threading arguments~\cite{Oshikawa2000,Yao2020}, gap upper bounds above a unique ground state~\cite{Hastings2004,Nachtergaele2007}, fractional indices for a size-independent ground-state manifold whose internal splitting is smaller than half the gap~\cite{Bachmann2021}, Drude-weight relations for flux-shifted excitations~\cite{Oshikawa2003}, and low-energy constructions under local matrix-element hypotheses~\cite{Hastings2005}. By eliminating every rank bound and bandwidth restriction below the cut, Theorem~\ref{thm:main-orbit} applies equally to high-lying isolated many-body bands, flat-band or scar-like manifolds whose degeneracy grows arbitrarily with \(V\), and arbitrary energy cuts on finite clusters with tilted boundary conditions~\cite{Yao2020}. The Smith normal form formula \(D_N = (s/\gcd(s,\abs{N}))(t/\gcd(t,\abs{N}))\) shows that whenever \(\gcd(N, V) = 1\) (whether \(G\) is cyclic or not), \(D_N = V\) and every isolated band \((a, b]\) with both \((a, a + g)\) and \((b, b + g)\) vacant distributes its states uniformly across all \(V\) momentum sectors; for general \(N\), tilted cyclic clusters with \(q(\ell, 1) = 0\) attain \(D_N = V / \gcd(V, \abs{N})\). Moreover, the spacing theorem~\eqref{eq:main-spacing} has two distinct regimes: whenever \(D_N \nmid d_b\) it forces an eigenvalue \(e\) strictly inside \((b, b + g)\) (so \(0 < e - b < g\)), whereas whenever \(0 < d_b < D_N\) it yields an explicit increment of at least \(\min\{D_N - d_b,\, \lfloor h / g \rfloor\}\) in shrinking windows of width \(h = O(L^{-\beta})\) (\(\beta \in (0, 1)\)).

\paragraph{Thermodynamic floor for two-dimensional Bose metals.}
For two-dimensional \(U(1)\) systems satisfying the two-sided imaginary-frequency optical condition~\eqref{eq:ir-linear} (which forces \(F_\nu(v) \to 0\) as \(\nu \downarrow 0\) without asserting equivalence to finite real-frequency DC conductivity), Theorems~\ref{thm:main-shells}, \ref{thm:main-extensive}, and~\ref{thm:main-pressure} establish two sharply different regimes of excitations:
\begin{enumerate}
  \item \emph{Fixed open energy shells:} Under local convergence of low-energy states, every fixed positive energy shell \(((1-\delta)E, (1+\delta)E)\) carries superpolynomial multiplicity \(\ge V^d\) in every momentum sector inside the cone \(\norm{u}_\infty \le c_* E\), ruling out any polynomial-multiplicity quasiparticle ceiling at finite energy regardless of torus aspect ratio.
  \item \emph{Extensive thermodynamic floor without ground-state convergence:} Even without assuming that finite-volume periodic ground states converge to the metallic minimizer (a delicate issue whenever competing ordered or insulating phases coexist at zero temperature), a single energy-density minimizer obeying~\eqref{eq:ir-linear} enforces an extensive single-sector logarithmic state count \(\ge c V u^{3/4}\) down to \(u = B / L\) (where total energy scales as \(L\) and \(\log d_q \gtrsim L^{5/4}\)), a quartic pressure increment \(P(T) - P(0) \ge c' T^4\), and the cubic entropy floor \(\liminf_{i \to \infty} s_{X_i}(T) \ge c' T^3\).
\end{enumerate}
It is instructive to compare this rigorous floor with familiar two-dimensional gapless phases. In two spatial dimensions, a linearly dispersing Goldstone boson or acoustic phonon (\(\omega \sim k\)) contributes \(s(T) \sim T^2\) and \(P(T) - P(0) \sim T^3\); a two-dimensional Fermi liquid contributes \(s(T) \sim T\) and \(P(T) - P(0) \sim T^2\); the exciton Bose liquid of Paramekanti--Balents--Fisher~\cite{Paramekanti2002} predicts \(C_V \sim T \log(\Omega_0 / T)\) (hence \(s(T) \sim T \log(\Omega_0 / T)\)); and the \(d\)-wave correlated critical Bose liquid of Motrunich--Fisher~\cite{Motrunich2007} predicts \(C_V \sim T^{2/3}\) (hence \(s(T) \sim T^{2/3}\)). Because \(T^{2/3} \gg T \log(\Omega_0 / T) \gg T \gg T^2 \gg T^3\) as \(T \downarrow 0\), our bound \(\liminf_{i \to \infty} s_{X_i}(T) \ge c' T^3\) is consistent with all of these gapless bosonic and fermionic scalings while unconditionally ruling out an activated low-temperature entropy density \(s(T) = O(T^{-\alpha}\ee^{-\Delta / T})\) (\(\Delta > 0\), fixed \(\alpha\)) purely from the zero-temperature imaginary-frequency response~\eqref{eq:ir-linear}, with zero quasiparticle or weak-coupling assumptions.

\paragraph{Scope and open problems.}
To keep the mathematical scope transparent, several natural questions remain outside the present theorems:
\begin{itemize}
  \item \emph{Microscopic realization:} Theorems~\ref{thm:main-shells}--\ref{thm:main-pressure} are structural implications of~\eqref{eq:ir-linear}; they do not construct a concrete finite-range Hamiltonian realizing~\eqref{eq:ir-linear}, nor does the existence of an energy-density minimizer (Proposition~\ref{prop:var}) supply~\eqref{eq:ir-linear}.
  \item \emph{Optimal exponents and boundary threshold:} Whether the exponents \(u^{3/4}\) and \(T^4\) (and the single-sector boundary-cost regime \(L u \ge B\)) can be sharpened toward \(T^2\) or \(T^3\) without additional hypotheses on spatial correlation decay or quasiparticle structure remains open.
  \item \emph{Infinite-plane multiplicity and distinct eigenvalues:} Theorem~\ref{thm:main-shells}(2) counts complex dimensions (including degeneracy) on finite periodic tori with a volume threshold depending on \((E, \delta, d)\); it does not establish infinite Haar spectral multiplicity in the infinite-plane GNS representation, prescribed shrinking rates for \(\delta_i\) or \(E_i\), or lower bounds on the number of \emph{distinct} eigenvalues.
  \item \emph{Limiting filling and real-frequency observables:} Theorem~\ref{thm:main-extensive} allows the selected integer charge \(q\) to vary with the torus and energy window without prescribing its limiting filling fraction; likewise, our results make no assertion regarding pointwise real-frequency optical conductivity, positive-temperature DC transport, residual zero-temperature entropy, or pointwise specific-heat lower bounds (since convexity controls only integrated pressure increments and one-sided entropy derivatives).
\end{itemize}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

All sixteen main theorems underlying Theorems~\ref{thm:main-orbit}--\ref{thm:main-pressure}, Theorem~\ref{thm:abstract-orbit}, Theorem~\ref{thm:torus-shell}, Proposition~\ref{prop:smith}, and Proposition~\ref{prop:var} have been formally proved from first principles in Lean~4.36.0~\cite{Lean4} over Mathlib~v4.36.0~\cite{Mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) in the Lake package \code{holsm_counting} of the accompanying standalone Apache-2.0 repository \code{holsm-counting-lean}, hosted at \url{https://github.com/takkyu2/holsm-counting-lean} (commit \code{1d7eb58}, Zenodo DOI \url{https://doi.org/10.5281/zenodo.25667914}). No external mathematical-physics theorem is assumed as an axiom, and no floating-point arithmetic, numerical solver, or external data file enters any proof. Two auxiliary modules, \code{Holsm/Cone.lean} and \code{Holsm/Barrier.lean}, adapt the finite-speed propagation and half-disk barrier estimates from the companion repository \code{master-pinch-lean} (\url{https://github.com/takkyu2/master-pinch-lean}, Zenodo \url{https://doi.org/10.5281/zenodo.25613878}), with no Lake dependency; all sixteen targets and the remaining 289 modules under \code{Holsm/} are proved independently.

\subsection{Repository structure and declaration concordance}\label{subsec:concordance}

The standalone specification file \code{Challenge.lean} (985 physical lines, 42,843 bytes) imports only pinned \code{Mathlib}, shares its public definition preamble verbatim with \code{Holsm/Statement.lean}, and places one private specification postulate \code{private axiom spec_*} of exact target type at each of the sixteen named theorem slots listed in \code{comparator.json}. The proof entry point \code{Solution.lean} imports no part of \code{Challenge.lean} and proves all sixteen comparison targets across 292 project modules (\code{Solution.lean} and 291 modules under \code{Holsm/}; 294 Lean \code{module} files total including \code{Challenge.lean} and \code{Axioms.lean}, totaling 29,595 physical lines across the 294 Lean files, within 319 repository files and 1,414,466 bytes overall), with zero \code{sorry} placeholders and sole reliance on Lean's three standard axioms \code{[propext, Classical.choice, Quot.sound]}.

Table~\ref{tab:concordance} maps all sixteen verified comparison targets in \code{Challenge.lean} / \code{Solution.lean} to the results in this paper and their proof modules. Table~\ref{tab:defs-concordance} maps the principal mathematical definitions, observables, predicates, and proof stages of Sections~\ref{sec:intro}--\ref{sec:pressure} to their exact Lean declarations.

\begin{table}[htbp]
\centering\scriptsize
\caption{Concordance between all sixteen verified comparison targets in \code{Challenge.lean} / \code{Solution.lean} (namespace \code{Holsm}) and the theorems in this manuscript.}
\label{tab:concordance}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{4.4cm}@{}}
\toprule
Paper result & Verified Lean target (\code{Holsm.*}) & Proof module \\
\midrule
Thm.~\ref{thm:abstract-orbit} & \code{torus_orbit} & \code{Holsm/TorusOrbit.lean} \\
Prop.~\ref{prop:smith}(2) & \code{orbit_smith} & \code{Holsm/Smith.lean} \\
Prop.~\ref{prop:smith}(3), Thm.~\ref{thm:main-orbit}(2) & \code{quotient_factors} & \code{Holsm/Factors.lean} \\
Thm.~\ref{thm:main-orbit}(1) & \code{Spin.orbit} & \code{Holsm/SpinOrbit.lean} \\
Thm.~\ref{thm:main-orbit}(3), Sec.~\ref{subsec:spacing} & \code{Spin.spacing} & \code{Holsm/Spacing.lean} \\
\midrule
Thm.~\ref{thm:main-shells}(1), Sec.~\ref{subsec:neumann} & \code{Spin.state_response} (plane limit; torus equality via helper \code{Spin.state_optical}) & \code{Holsm/PlaneKernel.lean} \\
Thm.~\ref{thm:torus-shell} & \code{torus_shell} & \code{Holsm/TorusShell.lean} \\
Thm.~\ref{thm:main-shells}(2), Sec.~\ref{sec:shells} & \code{Spin.state_shell} & \code{Holsm/StateResults.lean} \\
\midrule
Thm.~\ref{thm:main-extensive}~\eqref{eq:main-extensive} & \code{Spin.state_count} & \code{Holsm/StateResults.lean} \\
Thm.~\ref{thm:main-extensive}~\eqref{eq:main-window} & \code{Spin.state_window} & \code{Holsm/SpinWindow.lean} \\
\midrule
Thm.~\ref{thm:main-pressure}(1), Sec.~\ref{subsec:pressure-limit} & \code{Spin.equilibrium} (unconditional convexity via helper \code{Spin.convex_limit}) & \code{Holsm/SpinLimit.lean}, \code{Holsm/ConvexPressure.lean} \\
Thm.~\ref{thm:main-pressure}(1), Prop.~\ref{prop:var} & \code{Spin.variational_limit} & \code{Holsm/PressureMinimum.lean} \\
Thm.~\ref{thm:main-pressure}(2) (finite size) & \code{Spin.state_finite_pressure} & \code{Holsm/StateResults.lean} \\
Thm.~\ref{thm:main-pressure}(2) (thermodynamic) & \code{Spin.state_pressure} & \code{Holsm/StateResults.lean} \\
Thm.~\ref{thm:main-pressure}(3) (microcanonical) & \code{Spin.state_entropy} & \code{Holsm/SpinEntropy.lean} \\
Thm.~\ref{thm:main-pressure}(2)--(3) (convexity, Gibbs) & \code{Spin.state_equilibrium} & \code{Holsm/SpinEntropy.lean} \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\scriptsize
\caption{Concordance between principal mathematical definitions, hypotheses, and proof stages in Sections~\ref{sec:intro}--\ref{sec:pressure} and their Lean declarations in \code{Challenge.lean} / \code{Holsm/Statement.lean} and \code{Holsm/}.}
\label{tab:defs-concordance}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{5.6cm}@{}}
\toprule
Section & Mathematical concept or proof step & Lean declarations / modules \\
\midrule
Sec.~\ref{subsec:setup} & Quotients, volume, shortest lifts, shape bound, diverging period; tensor-product model, tori, charge sectors, translations, invariant states, energy-density minimizers & \code{vol}, \code{side}, \code{Shortest}, \code{NoWrap}, \code{growing}, \code{Spins}, \code{Spin.onSites}, \code{Spin.Model}, \code{Spin.Period}, \code{Spin.Torus}, \code{Spin.Growing}, \code{sector}, \code{Spin.U}, \code{Spin.slice}, \code{Spin.Reference}, \code{Spin.Invariant}, \code{Spin.Invariant.minimum} \\
Sec.~\ref{subsec:setup}, \ref{sec:optics}, \ref{subsec:shell-formulations} & Peierls polarization, cutoff Kubo test, plane optical limit, infrared linear scaling~\eqref{eq:ir-linear}, one-axis condition~\eqref{eq:one-axis-opt}, reciprocal mesh & \code{Ward.polarization}, \code{Ward.kubo}, \code{Spin.Model.test}, \code{Spin.Invariant.optical}, \code{BM4}, \code{uniformResponse}, \code{opticalBM}, \code{Crystal}, \code{Crystal.Local}, \code{torusTests}, \code{mesh} \\
Sec.~\ref{sec:orbit} & Vacant cut, orbit law, abstract fixed-charge torus; Sylvester time averaging, Lieb--Robinson cone, separated edges, telescoping, transport, Smith factors & \code{vacant}, \code{OrbitLaw}, \code{FixedTorus}, \code{orbitSize}; \code{SpectralCut}, \code{Cut}, \code{Cone}, \code{Seams}, \code{Flow}, \code{Scales}, \code{Energy}, \code{Transfer}, \code{Primitive}, \code{Orbit}, \code{Islands}, \code{Smith}, \code{Factors} \\
Sec.~\ref{sec:optics} & Compact-time Neumann contraction, Lehmann equivalence, finite-volume Ward bound, barycentric stencil, half-disk barrier, asymmetric raising multiplier & \code{Damped}, \code{Neumann}, \code{TimeContraction}, \code{KernelUniform}, \code{PlaneKernel}, \code{Lehmann}, \code{Ward}, \code{Longitudinal}, \code{Stencil}, \code{Continuation}, \code{Barrier}, \code{Optics}, \code{Calibration} \\
Sec.~\ref{sec:shells} & Cold-vector screening, joint three-step signal, discrete momentum tuning, first-crossing projection, Bessel overlap bound & \code{Cold}, \code{Screen}, \code{Subdivision}, \code{Combination}, \code{Tuning}, \code{Sparse}, \code{Across}, \code{Beam}, \code{Coupled}, \code{Shell} \\
Sec.~\ref{sec:extensive} & Ultralimit GNS realization, Cayley two-Kraus local stability, interior core field, tent packets, resolvent saturation, reset comparison, seed extraction, forward--descent packing & \code{StateSpace}, \code{Repeat}, \code{Variation}, \code{CayleyStep}, \code{Stability}, \code{Ground}, \code{PlaneLimit}, \code{Tent}, \code{Cap}, \code{Saturation}, \code{Bright}, \code{Reset}, \code{Deposit}, \code{Seed}, \code{Packing}, \code{Steps}, \code{Density}, \code{OneMomentum} \\
Sec.~\ref{sec:pressure} & Disjoint nearest-domain tiling, interleaving limit, periodization trial, averaged ground state, Boltzmann supporting line, convex slopes & \code{SpinCover}, \code{Copies}, \code{Peierls}, \code{Tiled}, \code{SpinLimit}, \code{DensityLower}, \code{AveragedState}, \code{PressureMinimum}, \code{Boltzmann}, \code{ConvexPressure} \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Verification record and independent rational checks}\label{subsec:verif-record}

Full single-pass mechanical verification was executed on an \code{x86_64} Linux host on 2026-12-26 UTC from a clean project build directory after restoring the pinned Mathlib~v4.36.0 cache via \code{scripts/verify.sh} with four parallel workers (outputs saved in \code{docs/verification/verification.log} and \code{docs/verification/build.log}):
\begin{enumerate}
  \item \emph{Clean build and static audit:} All 293 project modules (\code{Solution}, \code{Challenge}, and 291 modules under \code{Holsm/}) compiled in 813.85~s (18,837 Lake jobs) with zero errors and zero warnings; static source and dependency audits confirmed all 294 \code{module} files, exact preamble agreement between \code{Challenge.lean} and \code{Holsm/Statement.lean}, 16 matched comparison slots, zero forbidden primitives, and 9 clean pinned dependencies.
  \item \emph{Axiom audit:} \code{Axioms.lean} checked {\ttfamily\#print axioms} on all 16 comparison targets and 79 auxiliary declarations (95 declarations, 2.22~s), reporting exclusively \code{[propext, Classical.choice, Quot.sound]}.
  \item \emph{Dual-kernel Lake Comparator replay:} The comparison wrapper \code{scripts/compare.sh} verified that \code{comparator.json} omits \code{external_kernels}, enabled the verifier \texttt{con-ron -\/-jobs=2 -\/-verified} (release \code{v4.37.0-rc2}) via a temporary configuration file, and ran \code{lake comparator}~\cite{LeanReference} inside Linux \code{bubblewrap} namespaces (267.05~s total, peak sampled tree RSS 7.83~GiB). Both \code{con-ron} (79,455 exported declarations; 20.01~s sampled first-to-last observation span) and Lean's default kernel (176.13~s sampled first-to-last observation span) accepted the solution (\code{Your solution is okay!}). Total single-pass wall time was 1,083~s (18~min 3~s).
  \item \emph{Independent rational stress tests:} \code{scripts/finite.py} (Python standard library only, exact integer and rational arithmetic, zero randomness) verified 136,704 hard-core configurations across four rectangular and tilted tori (8,236 translation orbits, 270 cuts, 109,812 momentum equalities), 162 rational two-level optical-kernel identities, 216 strict open-shell crossings, 16,281 discrete momentum decompositions, and 288 exact insertion-count and pressure-rescaling checks in 1.00~s.
\end{enumerate}

The packaging notes for the standalone repository report English documentation updates, Palomar v0.4 metadata additions, and comment-only cleanup in 22 Lean files (removing private monorepo commit hashes and internal note numbers). The current source fingerprints (non-comment Lean SHA-256 \code{d095fcee...}, full Lean SHA-256 \code{0525904a...}, 310-input manifest SHA-256 \code{ae92dfb9...}) were independently reproduced offline via \texttt{python3 -B scripts/check.py -\/-manifest}, and the separate \code{PalomarSubmission} static checks are recorded in \code{docs/verification/registry.log}. Local mechanical verification constitutes self-assessment rather than hosted registry execution or independent peer review; the English exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} has no separate machine certification independent of the Lean proof terms.


\begin{thebibliography}{99}
\raggedright
\small
\setlength{\itemsep}{0.16\baselineskip}
\interlinepenalty=10000

\bibitem{Lieb1961}
E.~Lieb, T.~Schultz and D.~Mattis,
\emph{Two soluble models of an antiferromagnetic chain}.
Annals of Physics \textbf{16}, 407--466 (1961).
\href{https://doi.org/10.1016/0003-4916(61)90115-4}{doi:10.1016/0003-4916(61)90115-4}.

\bibitem{Oshikawa2000}
M.~Oshikawa,
\emph{Commensurability, excitation gap, and topology in quantum many-particle systems on a periodic lattice}.
Physical Review Letters \textbf{84}, 1535--1538 (2000).
\href{https://doi.org/10.1103/PhysRevLett.84.1535}{doi:10.1103/PhysRevLett.84.1535}.

\bibitem{Hastings2004}
M.~B.~Hastings,
\emph{Lieb--Schultz--Mattis in higher dimensions}.
Physical Review B \textbf{69}, 104431 (2004).
\href{https://doi.org/10.1103/PhysRevB.69.104431}{doi:10.1103/PhysRevB.69.104431}.

\bibitem{Nachtergaele2007}
B.~Nachtergaele and R.~Sims,
\emph{A multi-dimensional Lieb--Schultz--Mattis theorem}.
Communications in Mathematical Physics \textbf{276}, 437--472 (2007).
\href{https://doi.org/10.1007/s00220-007-0342-z}{doi:10.1007/s00220-007-0342-z}.

\bibitem{Yao2020}
Y.~Yao and M.~Oshikawa,
\emph{Generalized boundary condition applied to Lieb--Schultz--Mattis-type ingappabilities and many-body Chern numbers}.
Physical Review X \textbf{10}, 031008 (2020).
\href{https://doi.org/10.1103/PhysRevX.10.031008}{doi:10.1103/PhysRevX.10.031008}.

\bibitem{Bachmann2021}
S.~Bachmann, A.~Bols, W.~De Roeck and M.~Fraas,
\emph{Rational indices for quantum ground state sectors}.
Journal of Mathematical Physics \textbf{62}, 011901 (2021).
\href{https://doi.org/10.1063/5.0021511}{doi:10.1063/5.0021511}.

\bibitem{Oshikawa2003}
M.~Oshikawa,
\emph{Insulator, conductor, and commensurability: A topological approach}.
Physical Review Letters \textbf{90}, 236401 (2003).
\href{https://doi.org/10.1103/PhysRevLett.90.236401}{doi:10.1103/PhysRevLett.90.236401}.
Erratum: Physical Review Letters \textbf{91}, 109901 (2003).
\href{https://doi.org/10.1103/PhysRevLett.91.109901}{doi:10.1103/PhysRevLett.91.109901}.

\bibitem{Hastings2005}
M.~B.~Hastings,
\emph{Sufficient conditions for topological order in insulators}.
Europhysics Letters \textbf{70}, 824--830 (2005).
\href{https://doi.org/10.1209/epl/i2005-10046-x}{doi:10.1209/epl/i2005-10046-x}.

\bibitem{Fisher1990}
M.~P.~A.~Fisher, G.~Grinstein and S.~M.~Girvin,
\emph{Presence of quantum diffusion in two dimensions: Universal resistance at the superconductor--insulator transition}.
Physical Review Letters \textbf{64}, 587--590 (1990).
\href{https://doi.org/10.1103/PhysRevLett.64.587}{doi:10.1103/PhysRevLett.64.587}.

\bibitem{Das1999}
D.~Das and S.~Doniach,
\emph{Existence of a Bose metal at \(T = 0\)}.
Physical Review B \textbf{60}, 1261--1275 (1999).
\href{https://doi.org/10.1103/PhysRevB.60.1261}{doi:10.1103/PhysRevB.60.1261}.

\bibitem{Phillips2003}
P.~Phillips and D.~Dalidovich,
\emph{The elusive Bose metal}.
Science \textbf{302}, 243--247 (2003).
\href{https://doi.org/10.1126/science.1088253}{doi:10.1126/science.1088253}.

\bibitem{Kapitulnik2019}
A.~Kapitulnik, S.~A.~Kivelson and B.~Spivak,
\emph{Colloquium: Anomalous metals: Failed superconductors}.
Reviews of Modern Physics \textbf{91}, 011002 (2019).
\href{https://doi.org/10.1103/RevModPhys.91.011002}{doi:10.1103/RevModPhys.91.011002}.

\bibitem{Kohn1964}
W.~Kohn,
\emph{Theory of the insulating state}.
Physical Review \textbf{133}, A171--A181 (1964).
\href{https://doi.org/10.1103/PhysRev.133.A171}{doi:10.1103/PhysRev.133.A171}.

\bibitem{Scalapino1993}
D.~J.~Scalapino, S.~R.~White and S.~Zhang,
\emph{Insulator, metal, or superconductor: The criteria}.
Physical Review B \textbf{47}, 7995--8007 (1993).
\href{https://doi.org/10.1103/PhysRevB.47.7995}{doi:10.1103/PhysRevB.47.7995}.

\bibitem{Wallin1994}
M.~Wallin, E.~S.~S{\o}rensen, S.~M.~Girvin and A.~P.~Young,
\emph{Superconductor-insulator transition in two-dimensional dirty boson systems}.
Physical Review B \textbf{49}, 12115--12139 (1994).
\href{https://doi.org/10.1103/PhysRevB.49.12115}{doi:10.1103/PhysRevB.49.12115}.

\bibitem{Seidel2005}
A.~Seidel, H.~Fu, D.-H.~Lee, J.~M.~Leinaas and J.~Moore,
\emph{Incompressible quantum liquids and new conservation laws}.
Physical Review Letters \textbf{95}, 266405 (2005).
\href{https://doi.org/10.1103/PhysRevLett.95.266405}{doi:10.1103/PhysRevLett.95.266405}.

\bibitem{HastingsWen2005}
M.~B.~Hastings and X.-G.~Wen,
\emph{Quasiadiabatic continuation of quantum states: The stability of topological ground-state degeneracy and emergent gauge invariance}.
Physical Review B \textbf{72}, 045141 (2005).
\href{https://doi.org/10.1103/PhysRevB.72.045141}{doi:10.1103/PhysRevB.72.045141}.

\bibitem{Bachmann2012}
S.~Bachmann, S.~Michalakis, B.~Nachtergaele and R.~Sims,
\emph{Automorphic equivalence within gapped phases of quantum lattice systems}.
Communications in Mathematical Physics \textbf{309}, 835--871 (2012).
\href{https://doi.org/10.1007/s00220-011-1380-0}{doi:10.1007/s00220-011-1380-0}.

\bibitem{Lieb1972}
E.~H.~Lieb and D.~W.~Robinson,
\emph{The finite group velocity of quantum spin systems}.
Communications in Mathematical Physics \textbf{28}, 251--257 (1972).
\href{https://doi.org/10.1007/BF01645779}{doi:10.1007/BF01645779}.

\bibitem{Wang2020}
Z.~Wang and K.~R.~A.~Hazzard,
\emph{Tightening the Lieb--Robinson bound in locally interacting systems}.
PRX Quantum \textbf{1}, 010303 (2020).
\href{https://doi.org/10.1103/PRXQuantum.1.010303}{doi:10.1103/PRXQuantum.1.010303}.

\bibitem{Kubo1957}
R.~Kubo,
\emph{Statistical-mechanical theory of irreversible processes. I. General theory and simple applications to magnetic and conduction problems}.
Journal of the Physical Society of Japan \textbf{12}, 570--586 (1957).
\href{https://doi.org/10.1143/JPSJ.12.570}{doi:10.1143/JPSJ.12.570}.

\bibitem{Giuliani2012}
A.~Giuliani, V.~Mastropietro and M.~Porta,
\emph{Universality of conductivity in interacting graphene}.
Communications in Mathematical Physics \textbf{311}, 317--355 (2012).
\href{https://doi.org/10.1007/s00220-012-1444-9}{doi:10.1007/s00220-012-1444-9}.

\bibitem{Buchholz1990}
D.~Buchholz,
\emph{Harmonic analysis of local operators}.
Communications in Mathematical Physics \textbf{129}, 631--641 (1990).
\href{https://doi.org/10.1007/BF02097109}{doi:10.1007/BF02097109}.

\bibitem{Bachmann2016}
S.~Bachmann, W.~Dybalski and P.~Naaijkens,
\emph{Lieb--Robinson bounds, Arveson spectrum and Haag--Ruelle scattering theory for gapped quantum spin systems}.
Annales Henri Poincar\'e \textbf{17}, 1737--1791 (2016).
\href{https://doi.org/10.1007/s00023-015-0440-y}{doi:10.1007/s00023-015-0440-y}.

\bibitem{Bratteli1978}
O.~Bratteli, A.~Kishimoto and D.~W.~Robinson,
\emph{Ground states of quantum spin systems}.
Communications in Mathematical Physics \textbf{64}, 41--48 (1978).
\href{https://doi.org/10.1007/BF01940760}{doi:10.1007/BF01940760}.

\bibitem{Bratteli1997}
O.~Bratteli and D.~W.~Robinson,
\emph{Operator Algebras and Quantum Statistical Mechanics 2: Equilibrium States. Models in Quantum Statistical Mechanics},
2nd ed., Texts and Monographs in Physics, Springer, Berlin (1997).
\href{https://doi.org/10.1007/978-3-662-03444-6}{doi:10.1007/978-3-662-03444-6}.

\bibitem{Ruelle1969}
D.~Ruelle,
\emph{Statistical Mechanics: Rigorous Results}.
W.~A.~Benjamin, New York (1969).

\bibitem{Israel1979}
R.~B.~Israel,
\emph{Convexity in the Theory of Lattice Gases}.
Princeton Series in Physics, Princeton University Press, Princeton (1979).

\bibitem{Reible2022}
B.~Reible, C.~Hartmann and L.~Delle Site,
\emph{Two-sided Bogoliubov inequality to estimate finite size effects in quantum molecular simulations}.
Letters in Mathematical Physics \textbf{112}, 97 (2022).
\href{https://doi.org/10.1007/s11005-022-01586-3}{doi:10.1007/s11005-022-01586-3}.

\bibitem{Paramekanti2002}
A.~Paramekanti, L.~Balents and M.~P.~A.~Fisher,
\emph{Ring exchange, the exciton Bose liquid, and bosonization in two dimensions}.
Physical Review B \textbf{66}, 054526 (2002).
\href{https://doi.org/10.1103/PhysRevB.66.054526}{doi:10.1103/PhysRevB.66.054526}.

\bibitem{Motrunich2007}
O.~I.~Motrunich and M.~P.~A.~Fisher,
\emph{\(d\)-wave correlated critical Bose liquids in two dimensions}.
Physical Review B \textbf{75}, 235116 (2007).
\href{https://doi.org/10.1103/PhysRevB.75.235116}{doi:10.1103/PhysRevB.75.235116}.

\bibitem{Lean4}
L.~de Moura and S.~Ullrich,
\emph{The Lean 4 theorem prover and programming language}.
In \emph{Automated Deduction -- CADE 28},
Lecture Notes in Computer Science \textbf{12699}, Springer, 625--635 (2021).
\href{https://doi.org/10.1007/978-3-030-79876-5_37}{doi:10.1007/978-3-030-79876-5\_37}.

\bibitem{Mathlib}
The mathlib Community,
\emph{The Lean mathematical library}.
In \emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs},
ACM, 367--381 (2020).
\href{https://doi.org/10.1145/3372885.3373824}{doi:10.1145/3372885.3373824}.

\bibitem{LeanReference}
The Lean reference manual contributors,
\emph{The Lean Language Reference}, version 4.36.0 (2026),
\href{https://lean-lang.org/doc/reference/4.36.0/External-Kernels/}{Chapter~27, External Kernels}, and
\href{https://lean-lang.org/doc/reference/4.36.0/ValidatingProofs/}{Validating a Lean Proof}.

\end{thebibliography}
\end{document}